\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=25mm,headheight=15pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{pine}{HTML}{006453}
\definecolor{ink}{HTML}{122F35}
\usepackage[colorlinks=true,allcolors=pine,pdfencoding=auto,
 pdftitle={Frankl-completeness at one quarter of the marked cube},
 pdfauthor={Shenhao Huang},pdfsubject={Research draft, version 1. Primarily AI-generated, without independent human peer review.},
 pdfkeywords={Frankl-completeness, union-closed sets, internal density, edge isoperimetry, Lean 4}]{hyperref}
\fancypagestyle{first}{\fancyhead{}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\rev}{782435c10c801c827ce650c4c2587f2c34072637f697d10e9ea1824675dbd7e7}
\newcommand{\src}[2]{\href{https://github.com/shenhuang343/frankl/blob/\rev/#1}{#2}}
\newcommand{\tree}{\href{https://github.com/shenhuang343/frankl/tree/\rev}{source tree}}

\newcommand{\sid}[1]{\src{formal/Frankl/#1.lean}{\texttt{#1}}}
\begin{document}
\thispagestyle{first}
\noindent{\sffamily\small\bfseries\color{pine} EXTREMAL SET THEORY \quad / \quad RESEARCH PREPRINT \quad / \quad v1}
\par\medskip
\noindent{\color{ink}\LARGE\bfseries Frankl-completeness at one quarter\\[3pt]of the marked cube}\par\medskip
\noindent\href{https://orcid.org/0009-0009-0442-9959}{\textbf{Shenhao Huang}}
\hfill 30 December 2026\par
\noindent{\small Southwest Petroleum University \enspace $\cdot$ \enspace
\href{https://orcid.org/0009-0009-0442-9959}{ORCID 0009-0009-0442-9959}}\par\medskip
\hrule\smallskip
\newcommand{\ep}{\varnothing}
\newcommand{\E}{\mathbb E}
\newcommand{\cA}{\mathcal A}
\newcommand{\cR}{\mathcal R}
\newcommand{\up}{\mathord{\uparrow}}
\newcommand{\gen}[1]{\langle #1\rangle}
\begin{abstract}
Suppose the unions of a prescribed family, including the empty union,
contain at least $2^{n-2}$ distinct subsets of a set of $n\ge5$ marked
elements. In every finite union-closed extension some mark occurs in
at least half the sets, even if the extension uses arbitrarily many
new elements. For two to four marks the same conclusion holds above
one quarter and can fail at equality. We also classify the internal
families of density at least one quarter when no mark has a strict
majority. After removing freely varying marks, at most four marks
remain. The proof uses weights from column counts and upward closures,
a reflection estimate for the cube boundary, and 142 rational
polynomial identities. The main implications have Lean 4 proofs.
\end{abstract}
\noindent{\small\textbf{Status.} Primarily AI-generated by OpenAI Codex.
The author's understanding of the arguments is partial.
There has been no independent human peer review.}

\section{Results}
All families consist of finitely many distinct finite sets, called rows.
A family is \emph{union-closed} if it contains $X\cup Y$ whenever it
contains $X,Y$. Let $V$ be a set of $n$ marked elements, also called
columns or marks. Write $H_i=\{X\in H:i\in X\}$ and
\[
 \rho_V(H)=2^{-n}|H\cap 2^V|,\qquad
 \gen P=\{\textstyle\bigcup Q:Q\subseteq P\}.
\]
Thus internal density counts whole rows contained in $V$. A row
meeting the outside contributes nothing. The empty union is included.

A prescription $P$ is \emph{Frankl-complete on $V$} if every union-closed
extension $H\supseteq P$ has $2|H_i|\ge |H|$ for some $i\in V$.
The number of additional columns in the extension is unrestricted.

\begin{theorem}\label{thm:fc}
Suppose $n\ge2$ and $\rho_V(\gen P)>1/4$, or $n\ge5$ and
$\rho_V(\gen P)\ge1/4$. In every union-closed $H\supseteq P$,
\begin{equation}\label{eq:goal}
 \exists i\in V\qquad 2|H_i|\ge |H\cup\{\ep\}|.
\end{equation}
In particular $P$ is Frankl-complete on $V$.
\end{theorem}
The test works on any subset of the marks. It also suffices to count
only the prescribed internal rows. For example, 128 internal unions on
any nine marks suffice. More generally, if $P$ fails completeness on $V$, then for every
$W\subseteq V$ with $|W|\ge5$ the number of its internal unions on $W$
is at most $2^{|W|-2}-1$.

The majority is strict if $H$ omits $\ep$.
The full cube on all available columns shows why strictness requires
more information about $H$. It extends any prescription on those columns
and makes every column occur in exactly half the rows. The second
theorem describes all possible internal families when the extension
reaches the quarter threshold and every mark is at or below half.

\clearpage
\begin{theorem}\label{thm:class}
Let $n\ge2$, let $H$ be union-closed, and assume
$\rho_V(H)\ge1/4$ and $2|H_i|\le |H|$ for all $i\in V$. Then
$\ep\in H$. Put
\[
 F=\{i\in V:\{i\}\in H\},\qquad R=V\setminus F,\qquad G=H\cap 2^R .
\]
For every $X\in H$ and $Y\subseteq F$ we have
$(X\setminus F)\cup Y\in H$. Thus
$H\cap 2^V=\{Y\cup Z:Y\subseteq F,\ Z\in G\}$.
The following list is exhaustive, and each entry occurs.
\begin{center}
\begin{tabular}{clc}
\toprule
$|R|$ & $G$ & $\rho_V(H)$\\
\midrule
$0,1,2$ & $\{\ep\}$ & $2^{-|R|}$\\
$2,3$ & $\{\ep,X\}$, where $X\subseteq R$, $|X|\ge2$ & $2^{1-|R|}$\\
$4$ & $\ep$, a pair, its complementary pair, and $R$ & $1/4$\\
$4$ & $\ep$, two distinct triples, and $R$ & $1/4$\\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}
\begin{corollary}\label{cor:gap}
If $n\ge2$ and $1/4<\rho_V(H)<1/2$ for a union-closed $H$,
some marked column occurs in strictly more than half the rows.
The same holds at $1/4$ for $n\ge5$ if $H$ has no internal singleton or pair.
\end{corollary}

\paragraph{Context.}
Frankl's conjecture asks for an element in at least half the rows of
any union-closed family with a nonempty row~\cite{survey}. It remains
open in this work.
The marked problem asks what a prescribed family forces in all of its
extensions. Poonen's criterion~\cite{poonen,errata} tests a common
weight vector on families stable under the prescription.
A reduction in~\cite{flow} uses one face of the cube at a time.
It draws on the generator arguments of Aguilera~\cite[Lemma 7]{ag}
and Long~\cite[Lemmas 3--4]{long} for density on the full support.
We prove the required direction here, retaining a positive term
for each minimal nonempty internal row of size at least three.

Earlier stages of this project gave sufficient internal densities
\src{fc/density.md}{$17/60$}, \src{fc/prices.md}{$5/18$},
\src{fc/sections.md}{$11/40$}, and \src{fc/census.md}{$39/148$}.
The argument below treats the quarter threshold directly. The
constant is best possible as a uniform strict threshold for all $n\ge2$,
by Section~\ref{sec:examples}. We make no optimality claim for large $n$.

\paragraph{Proof plan.}
On a minimal set of marks, deletion bounds control the weights.
Sections~\ref{sec:reduction}--\ref{sec:small} give the reduction and
the small dimensions. In higher dimensions we use the two faces of
each column to bound simultaneous losses in the weighted inequality.
Reflection and the boundary of a Boolean derivative give independent
constraints. Section~\ref{sec:comparison} combines them by exact
quadratic identities. Section~\ref{sec:class} proves the classification.

\section{A weighted inequality on one face}\label{sec:face}
Let $B\subseteq 2^V$. Write $X+i=X\cup\{i\}$ and
$\up\cA=\{Y:\exists X\in\cA,\ X\subseteq Y\}$ in the specified cube.
Set
\[
 \Gamma_i=\up B_i\subseteq 2^V,\qquad U=V\setminus\{i\},\qquad
 \cR_i=\{Y\subseteq U:Y+i\in\Gamma_i\},\qquad M=2^{n-1}.
\]
For a family $D\subseteq 2^U$ and $j\in U$ put
$D_{\bar j}=D\setminus D_j$ and $\delta_j(D)=|D_j|-|D_{\bar j}|$.
If $D$ is increasing (closed upwards), $\delta_j(D)$ counts the edges
entering $D$ in direction $j$, oriented from smaller to larger sets.
We seek positive weights satisfying, for every $i$ and every increasing
$D\supseteq\cR_i$ in $2^U$,
\begin{equation}\label{eq:face}
 \sum_{j\in U} q_j\delta_j(D)\ge (M-|D|)q_i.
\end{equation}
It matters that all such $D$ are tested. A family can fail
completeness even when one positive weight vector satisfies the
inequalities at $D=\cR_i$ for each $i$~\cite[Propositions 11--12]{pulaj}.

\begin{lemma}\label{lem:transfer}
Assume~\eqref{eq:face}. For every union-closed $H\supseteq B$,
\[
 L_q(H):=\sum_{i\in V}q_i(2|H_i|-|H|)\ge0.
\]
If $\ep\in H$ and $H\cap 2^V$ has a minimal nonempty member $R$
of size $r\ge3$, then
\[
 L_q(H)\ge\left(1-\frac{2r-1}{2^r-1}\right)\sum_{j\in R}q_j>0 .
\]
\end{lemma}
\begin{proof}
Let $E_i$ be all subsets of $U$ meeting every member of $B_i$.
For $A\subseteq E_i$ let $c_q(A)$ sum the weights $q_j$ of the
directed edges entering $A$ in $2^U$. We claim
\begin{equation}\label{eq:entry}
 c_q(A)\ge q_i|A|\qquad(A\subseteq E_i).
\end{equation}
For increasing $A$ apply~\eqref{eq:face} to the reflected complement
$D=\{Y\subseteq U: U\setminus Y\notin A\}$. It contains $\cR_i$ by
the hitting property, and reflection preserves the directional
boundary counts. In general minimize $c_q(A)-q_i|A|$ and choose a
largest minimizer. Write its two sections along a coordinate $k$
as $(S,T)$, lower first. The replacements $(S,S\cup T)$ and
$(S\cap T,T)$ are still inside $E_i$, have total size $2|A|$ and
each has $|T\setminus S|$ entries in direction $k$. The other entry
costs sum to at most twice the originals, since the entry indicator
of each directed edge is submodular (the sum on union and intersection
is at most the sum on the two sets). Both replacements must minimize,
so $S\subseteq T$ by maximality. This proves the claim.

Group rows of $H$ according to their part outside $V$. Within each
group the traces form a union-closed family $K\subseteq 2^V$ stable
under union with every row of $B$. Their scores $L_q(K)$ add to
$L_q(H)$. Fix one group and take
$C=\{V\setminus X:X\in K\}$. On its downward closure let $x(y)$ be
the least member of $C$ containing $y$, which exists by intersection
closure. Set
\[
 G_X=\{y:x(y)=X\},\qquad J_X=|G_X|,\qquad v(y)=1/J_{x(y)}
\]
and put $v=0$ outside the domain. Every class has mass one. For
$X\subseteq Z$ in $C$, adjoining $Z\setminus X$ injects $G_X$ into
$G_Z$, by monotonicity of closure and recovery by intersection with $X$.
Consequently $v$ is decreasing.

Let $A_i$ be the hitting event $E_i$ formed with $B\cup K$ in place
of $B$. On the domain of $x$,
\[
 y\in A_i\quad\Longleftrightarrow\quad i\in x(y)\setminus y.
\]
Indeed $V\setminus x(y)$ is the largest row of $K$ disjoint from $y$,
and stability allows any disjoint row of $B$ to be united with it.
Apply~\eqref{eq:entry} to the positive level sets of
$v\mathbf 1_{A_i}$ and integrate the level. An edge contributes
the positive part of the increment, hence only on entry to $A_i$,
where its contribution is the destination value of $v$. If $a_{ji}$
sums these values in direction $j$, with $a_{ii}=0$, then
\begin{equation}\label{eq:payment}
 q_i\sum_{y\in A_i}v(y)\le\sum_j q_j a_{ji}.
\end{equation}
By pairing in direction $j$ and using the unit masses,
\[
 2|K_j|-|K|=\Delta_j-2\sum_{y\in A_j}v(y),\qquad
 \Delta_j=\sum_{y\subseteq V\setminus\{j\}}(v(y)-v(y+j)).
\]
In fact the pair sum counts $j\notin y$ positively, and the correction
reverses the sign when $j$ belongs to the closure but is missing from $y$.

We show $\Delta_j\ge 2\sum_i a_{ji}$. Edges leaving the domain have
nonnegative drop and zero destination mass. Edges within a class
contribute nothing. Group the rest by the classes $X\to Z$ at the ends.
Here $j\notin X$, $Z=x(X+j)$, and every $y\in G_X$ gives such an edge,
since closing before adjoining $j$ leaves the final closure unchanged.
Write $p=|Z\setminus(X+j)|$ and $u=J_X/J_Z$. The drop for this group
is $1-u$ and twice the entry sum is $2pu$, one entry for each extra
point at each upper endpoint. Adding any subset of the $p$ extra points
at the upper endpoint still gives a generator of $Z$, and intersection
with $X$ recovers $y$. Hence $2^pu\le1$.

If $Z\setminus\{j\}\notin C$, adjoining all $p$ extra points to $y$
without $j$ also generates $Z$, since the closure lies between
$Z\setminus\{j\}$ and $Z$. Thus $(2^p+1)u\le1$ and $2pu\le1-u$.
Otherwise sum over the $b$ groups ending at this $Z$ in direction $j$.
Their upper endpoints are disjoint, so $\sum u\le1$. One group starts
at $Z\setminus\{j\}$ and has $p=0$. Each other group has $2pu\le1$.
This gives $\sum 2pu\le b-1\le\sum(1-u)$.

Multiplying by $q_j$ and using~\eqref{eq:payment} proves $L_q(K)\ge0$.
For strictness take $K=H\cap 2^V$, $X=V\setminus R$, $Z=V\in C$.
For $j\in R$ we have $Z\setminus\{j\}\notin C$ by minimality of $R$.
Adjoining any nonempty subset of $R$ to a generator of $X$ generates
$Z$, since the complementary row of its closure is a proper subrow
of $R$ and must be empty. These give $(2^r-1)J_X$ distinct generators,
including the transition $X\to Z$ in direction $j$ with $p=r-1$.
Its excess $1-(2p+1)u$ is at least $1-(2r-1)/(2^r-1)$.
Summing over $j\in R$ proves the stated gain.
\end{proof}

\section{Reduction and the cube boundary}\label{sec:reduction}
Call a density on at least two marks \emph{sufficient} if it is above
$1/4$, or equals $1/4$ on at least five marks. The following local
statement will prove both main results.

\begin{proposition}\label{prop:local}
Let $\ep\in B\subseteq 2^V$ have sufficient density, with no singleton
or pair. If no proper subset of $V$ has sufficient density for $B$,
there are positive weights satisfying~\eqref{eq:face}.
\end{proposition}

For Theorem~\ref{thm:fc} take a minimal subset of the marks with
sufficient density for $\gen P$. Relabel this subset $V$ and take
$B=\gen P\cap 2^V$. Work in $H'=H\cup\{\ep\}$, which contains $B$.
A singleton forces half by injecting rows missing its mark into those
containing it by union. A pair does so because union with it injects
rows missing both marks into those containing both, giving nonnegative
sum of their two imbalances. Otherwise use Proposition~\ref{prop:local}
and Lemma~\ref{lem:transfer}. All column counts stay the same on returning
to $H$, proving~\eqref{eq:goal}.

We also obtain a useful implication for the classification. If $H$
itself has sufficient internal density and contains neither an internal
singleton nor an internal pair, some mark has a strict majority. Indeed
we may assume $\ep\in H$ by~\eqref{eq:goal}, applied with $P=H$.
Apply the same minimality argument to $H$. The selected family has
a nonempty member and every minimal nonempty member has size at least
three, so use the strict part of Lemma~\ref{lem:transfer}.

\paragraph{Reduction of the counts.}
Dimensions two and three in Proposition~\ref{prop:local} are impossible
by counting. For $n\ge5$ discard surplus rows, keeping $\ep$, so that
\begin{equation}\label{eq:local}
 |B|=2^{n-2},\qquad
 |B\cap 2^W|\le 2^{|W|-2}
 \quad(W\subsetneq V,\ |W|\ge2).
\end{equation}
The second bound is strict for $|W|\ge5$. A certificate for this smaller
$B$ suffices since the possible $D$ in~\eqref{eq:face} only increase in
number on discarding rows. We use no union closure of $B$.

\paragraph{Edge profile.}
Here we recall cube edge isoperimetry~\cite{hart}. Let $F(k)$ count
the ones in the binary expansions of $0,\ldots,k-1$. For a family
of size $k$ in the $r$-cube, the number of edges with exactly one end
in the family, divided by $2^r$, is at least
\[
 \phi(k/2^r)=(rk-2F(k))/2^r .
\]
Indeed $F(a+b)\ge F(a)+F(b)+\min(a,b)$. To see this assume $a\ge b>0$
and induct on $a+b$, the case $b=0$ being immediate and $a=b=1$
checked directly. Use
$F(2x)=2F(x)+x$ and $F(2x+1)=F(x)+F(x+1)+x$.
Split $a,b$ into their rounded halves, pairing the larger half of $a$
with the smaller of $b$ and vice versa. The two pair sums are the rounded
halves of $a+b$. The sum of the two minima is $b$, except when $a=b$
is odd, when it is $b-1$. The rounding term
$\lfloor(a+b)/2\rfloor-\lfloor a/2\rfloor-\lfloor b/2\rfloor$
adds one when both are odd. This proves the inequality.
Inducting over the two sections of sizes $a,b$ now bounds the internal
edges by $F(a)+F(b)+\min(a,b)\le F(k)$. Equality holds for the initial
binary segment by counting downward edges. This gives the profile.
It is independent of the dyadic representation, and
\begin{equation}\label{eq:phi}
 \phi(x)=\phi(1-x),\qquad
 \phi(x)=x+\tfrac12\phi(2x)\quad(0\le x\le1/2)
\end{equation}
by complementation and the initial segment.

For $x\le1/2$ we have $\phi(x)\ge\min(2x,1-x)$.
Indeed the recursion first gives $\phi(x)\ge x$ there, then
$\phi(x)\ge1/2$ on $[1/4,1/2]$ by reflection. On $[0,1/4]$ it
gives $2x$ as a lower bound. For $1/4\le x\le1/2$ use
$\phi(x)=1/2+\phi(4x-1)/4$ and the bounds
$\phi(z)\ge 2z$ for $z\le1/3$ and $\phi(z)\ge1-z$ for $1/3\le z\le1/2$
by induction on the dyadic denominator, reflecting above $1/2$.
More explicitly, for $x\le1/3$ apply $2z$ at $z=4x-1$.
For $x\ge1/3$ we need $\phi(z)\ge1-z$, which also follows by reflection
for $z\ge1/2$. The base values $0,1/2,1$ are immediate.
It follows that $\phi(x)\ge1/2$ throughout $[1/6,5/6]$, since on
$[1/6,1/4]$ the recursion gives $x+(1-2x)/2$ as a lower bound.
All profile statements here refer to dyadic arguments.

For $n=4$ there must be at least three triples in $B$, hence two
through each $i$. Thus $|\cR_i|\ge3$. On a three-cube the minimum
boundaries at sizes $3,4,5,6,7,8$ are $5,4,5,4,3,0$ by the formula.
All weights one give~\eqref{eq:face}.

\section{The endpoint on five and six marks}\label{sec:small}
We prove Proposition~\ref{prop:local} in these dimensions. In this
section all counts are unnormalized. Fix $i,D$ in~\eqref{eq:face}
and put
\[
 h=|D|,\quad r_j=|D_{\bar j}|,\quad d_j=h-2r_j,\quad
 s=\sum_{j\in U}d_j,\quad T=\sum_{j\in U}d_j^2,\quad L=\sum_{j\in U}q_jd_j .
\]
The target is $L\ge (M-h)q_i$. A mark $j$ is \emph{common} if $r_j=0$.
Write $m_k=|\Gamma_k|$ for $k\in V$, $x=|B_i|$ and
$A=B_{\bar i}\setminus\{\ep\}$, so $z=|A|=M/2-1-x$.
For $j\in U$ set $Y_j=\up A_j$ in $2^U$ and $b_j=|Y_j|+|Y_j\setminus D|$.
Then
\begin{equation}\label{eq:small}
 x\le m_i\le h,\qquad
 m_j\ge b_j+\max(x-r_j,m_i-2r_j).
\end{equation}
Indeed $Y_j$ and the lifts of $Y_j\setminus D$ contribute $b_j$.
Inside $D$, at least $x-r_j$ members lift to rows of $B_i$
containing $j$. Also any $X\in\cR_i$ with $X+i\notin\Gamma_j$ keeps
its witness from $B_i$ on deletion of $j$. There are at most $2r_j$
such $X$ since deletion has at most two preimages per row.

\subsection{Five marks}
Take $q_k=2+\min(8,m_k)$, $w=\min(8,m_i)$. Here $M=16$ and
\eqref{eq:local} gives $x\ge4$, $z\le3$ and, by varying $i$, $q_k\ge6$.
Every row of $A$ missing $j$ is the coatom $U\setminus\{j\}$.
Thus $b_j\ge z-1$ and~\eqref{eq:small} gives
\begin{equation}\label{eq:five}
 q_j\ge8-r_j,\quad q_j\ge 2+w-h+d_j,\quad
 q_j\ge\min(10,2+w-h+d_j+b_j).
\end{equation}
If $b_j\ge z$ or $b_j\ge z+1$, the first bound improves respectively
to $9-r_j$ or $10-r_j$. Call $j$ deficient if $b_j<z$.
Then $U\setminus\{j\}\in A$, so for each $k\ne j$ this coatom
and $U$ belong to $Y_k$. For $z\le2$ there is at most one deficient
mark. If a deficient $j$ is common, the coatom lies outside $D$,
so every $k\ne j$ has $b_k\ge3\ge z$. If $k$ is also common then
$b_k\ge z+1$, since a coatom missing $k$ in $A$ would give $j$ an
extra copy and prevent deficiency. Thus every row of $A$ contains
$k$, and the coatom missing $j$ gives the extra copy at $k$.

\paragraph{Geometry.}
The four-cube profile gives $s\ge10$ at $h=5,6,7,9,10$ and
$s\ge2(16-h)$ for $h\ge11$. For $h\le8$, if there is no common mark
then all four coatoms and $U$ occur. A singleton would force eight
rows sharing its mark. Hence
$s=\sum_{X\in D}(2|X|-4)\ge4+4\cdot2=12$.
At $h=4$ with $s<10$ there are at least two common marks, since
three coatoms and $U$ already give 10. At $h=9$ with $s<12$ the
reflected complement has seven rows and the same directional counts,
so $d_j=7$ for some $j$. For distinct $j,k$,
$d_j+d_k=2(|D_{jk}|-|D_{\bar j\bar k}|)\le8$.

Summing squares about 2 or 3 gives $T\ge4s-16$ and $T\ge6s-36$.
For even $h$ the $d_j$ are even and
$(d_j-2)(d_j-4)\ge0$ gives $T\ge6s-32$.
For $h=5$ with a common mark, $\sum_j(d_j-1)(d_j-3)\ge8$
by odd parity, so $T\ge4s-4$.

\paragraph{The inequalities.}
Throughout we have
\[
 L\ge6s,\qquad L\ge(8-h/2)s+T/2 .
\]
Replacing 8 by 9 in the second bound costs at most the sum of the
$d_j$ at deficient marks. We check $L\ge(16-h)(2+w)$.
\begin{itemize}
\item For $h\ge10$ the bound $6s$ suffices. At $h=9$ it also works
if $s\ge12$. Otherwise $d_j=7$ gives $q_j\ge w$ by~\eqref{eq:five}
and $L\ge7w+18$.
\item At $h=4$, if $s\ge10$ then $L\ge6s+(4s-16)/2\ge72$.
Otherwise two common marks have total weight at least 18, since
a deficient one forces weight 10 at the other.
\item At $h=5$, $s\ge12$ gives $L\ge(11/2)s+(4s-16)/2\ge82$.
Otherwise there is a common mark. If it is deficient the others
are not, so
\[
 L\ge (13/2)s+(4s-4)/2-\max(5,s-5)\ge78>77.
\]
\item At $h=6$, $s\ge12$ gives $L\ge5s+(6s-32)/2\ge80$.
Otherwise a common $j$ gives $L\ge6\cdot8+4\cdot6$, enough for
$w\le5$. For $w=6$, if $b_j\ge2$ then $q_j=10$.
If $b_j=1$ then $q_j\ge9$, and no other mark can be deficient
since that would give $|Y_j|\ge2$. Each remaining positive direction
has $d_k\ge2$ and $q_k\ge7$, giving $L\ge54+28$.
If $b_j=0$ then $z=1$ (as $x\le6$) and $b_k\ge3$ for $k\ne j$.
Each other positive direction has $r_k\le2$, hence $q_k\ge9$
by~\eqref{eq:small}, giving $L\ge48+36$.
\item At $h=7$, a common $j$ gives $L\ge7(2+w)+18$.
Otherwise $s\ge12$ and all $d_j\le6$. We have
$L\ge(9/2)s+(6s-36)/2\ge72$, enough for $w\le6$.
If $w=7$ and $z=3$, then $b_j\ge2$ gives $L\ge4s+T\ge84$.
For $z\le2$ the estimate with 9 loses at most one $d_j$.
Here $T\ge6s-36+2(d_j-3)$ since $(d_j-3)^2\ge2(d_j-3)$
by parity. Thus $L\ge(11/2)s+T/2-d_j\ge81$.
\item At $h=8$ a common mark suffices alone. Otherwise $s\ge12$,
$d_j\le6$ and $T\ge6s-32\ge40$. The bound $6s$ leaves only $w=8$.
With no deficiency $L\ge5s+T/2\ge80$. If $z=1$ and $j$ is deficient,
the other $b_k\ge2$ give $L\ge6s+T/2-2d_j\ge80$.
For $z=2$, $q_k\ge4+d_k$ except for a loss of at most one at one
mark, giving $L\ge4s+T-6$. For $z=3$ the same estimate holds
without loss.
\end{itemize}

\subsection{Six marks}
Here $M=32$, $x\ge9$ by the strict bound after one deletion,
$z=15-x$ and $w=m_i$. Use $q_j=Q(m_j)$, where
\[
\begin{array}{c|rrrrrr}
 b &9&10&11&12&13&\ge14\\ \hline
 Q(b)&75&81&86&90&97&100
\end{array}
\]
Deletion of two marks leaves at most four rows and deletion of three
at most two. One row is empty, so $t_j=|A_{\bar j}|\le3$ and
at most one row of $A$ misses any given pair. Since $b_j\ge z-t_j$,
\begin{equation}\label{eq:six}
 m_j\ge\max(9,12-r_j,w-2r_j).
\end{equation}
If $j$ is common, $m_j\ge w+z-t_j$. For $k\ne j$ at least
$t_j-1$ rows of $A$ miss $j$ and contain $k$. They lie outside $D$
and each has a distinct copy with $j$ in $Y_k$. Consequently
$b_k\ge\max(z-3+t_j-1,3(t_j-1))$. When $m_j\le13$,
$t_j\ge2+w-x\ge2$, so $x+b_k\ge13$ and $x+b_k\ge w+3$.
For $m_j=12$ we have $t_j\ge3+w-x$, hence $x+b_k\ge w+6$.
Thus for a common $j$ and $k\ne j$,
\begin{equation}\label{eq:copies}
 m_j\le13\ \Longrightarrow\ m_k\ge\max(13,w+3)-r_k,\qquad
 m_j=12\ \Longrightarrow\ m_k\ge w+6-r_k.
\end{equation}

\paragraph{No common mark and $h\le16$.}
All five coatoms and $U$ occur, and there is no singleton.
If $p$ pairs occur, summing $2|X|-5$ gives $s\ge h+14-2p$.
A pair forces three triples, and two pairs share at most one triple.
Thus one, two or three pairs force at least three, five or six triples.
Counting these along with the six largest sets and the pairs gives
\[
\begin{array}{c|ccccc}
 h &9&10\text{--}12&13,14&15&16\\\hline
 p\text{ at most}&0&1&2&3&4
\end{array}
\]
The bound $75s\ge(32-h)Q(h)$ follows except for $h=10,11$ with
one pair or $h=13$ with two. In the first two cases each endpoint
of the pair occurs at least nine times, counting the eight supersets
and the coatom missing the other endpoint. Thus for $h=10$ both
have $d_j\ge8$, $q_j\ge86$ by~\eqref{eq:six}, giving
$L\ge75\cdot22+2\cdot8\cdot11\ge22\cdot81$.
For $h=11$ both have $d_j\ge7$, $q_j\ge81$, giving
$L\ge75\cdot23+2\cdot7\cdot6\ge21\cdot86$.
For $h=13$ the two pairs meet since disjoint pairs force
$8+8-2=14$ supersets. Their common endpoint occurs at least
$8+8-4=12$ times, so $d_j\ge11$, $q_j\ge86$ and
$L\ge75\cdot23+11\cdot11\ge19\cdot97$.

\paragraph{Larger cuts and common marks.}
The five-cube profile gives
\[
\begin{array}{c|rrrrrrrrrrr}
 h &9&10&11&12&13&14&15&16&17&18\text{--}21&22\text{--}32\\\hline
 s\text{ at least}&19&20&21&20&21&20&19&16&19&20&2(32-h)
\end{array}
\]
For $h\ge18$ the bound $75s$ suffices. At $h=17$ it suffices unless
$s<20$. The reflected complement has size 15 and must have a common
mark, since otherwise the preceding paragraph gives $s\ge23$.
Thus $d_j=15$, $r_j=1$, $q_j\ge86$, giving
$L\ge75\cdot19+11\cdot15\ge1500$.

Suppose now $j$ is common in $D$, so $q_j\ge\max(90,q_i)$
by~\eqref{eq:six}. For $13\le h\le16$ the table gives
$L\ge h q_i+75(s-h)\ge(32-h)q_i$ using $q_i\le100$.
For $h=11,12$ each other positive direction has $r_k\le5$.
\begin{itemize}
\item At $h=11$ use $11\cdot90+750$ for $w\le10$ and
$11\cdot97+750$ for $m_j\ge13$. Otherwise $w=11$, $m_j=12$,
and~\eqref{eq:copies} gives weight at least 90 in every positive
direction.
\item At $h=12$ use $12\cdot90+600$ for $w\le10$,
$12\cdot100+600$ for $m_j\ge14$, and $12\cdot97+600$ for
$w\le11$, $m_j=13$. If $w\ge11$ and $m_j=12$, all positive
directions again have weight at least 90. For $w=12$, $m_j=13$,
the other positive directions have weight at least 81, giving
$L\ge12\cdot97+8\cdot81$.
\end{itemize}
At $h=9,10$ first take $s\ge h+12$. For $h=10$ use
$10\cdot90+12\cdot75$. For $h=9$ use $9\cdot97+12\cdot75$
if $m_j\ge13$. Otherwise $m_j=12$, so~\eqref{eq:copies} gives
$m_k\ge11$ for each other positive direction and $L\ge9\cdot90+12\cdot86$.

Finally, if $s<h+12$, delete the common mark from $D$ and take the
reflected complement on the four-cube. It has size $16-h$ and
boundary $s-h<12$, so has a common mark $k$ by the four-cube
argument. Thus $d_k=16-h$ and $r_k=h-8$. For $h=10,w=9$ use
$10\cdot90+750$. The remaining cases use~\eqref{eq:six}
and~\eqref{eq:copies} followed by
$L\ge75s+(q_j-75)h+(q_k-75)(16-h)$.
\begin{center}
\begin{tabular}{ccrrr}
\toprule
$(h,w)$ & $m_j$ & $q_k$ at least & $L$ at least & $(32-h)q_i$\\
\midrule
$(9,9)$ &12&100&1735&1725\\
$(9,9)$ &13&90&1728&1725\\
$(9,9)$ &$\ge14$&86&1727&1725\\
$(10,10)$ &12&100&1800&1782\\
$(10,10)$ &13&86&1786&1782\\
$(10,10)$ &$\ge14$&81&1786&1782\\
\bottomrule
\end{tabular}
\end{center}
This proves~\eqref{eq:face} through dimension six.

\section{Weights in higher dimensions}\label{sec:weights}
Assume $n\ge7$ and~\eqref{eq:local}. Use normalized counts
$[\cA]=|\cA|/M$ with $M=2^{n-1}$ throughout the remaining proof
of Proposition~\ref{prop:local}. Put
\[
 x_i=[B_i],\qquad u_i=[\Gamma_i],\qquad
 q_i=\min(1,x_i+u_i).
\]
Deletion of $i$ gives $u_i\ge x_i\ge1/4$, so $1/2\le q_i\le1$.
Fix $i$ and an increasing $D\supseteq\cR_i$ on $U$. Write
\[
 h=[D],\qquad d_k=[D_k]-[D_{\bar k}],\qquad
 s=\sum_{k\in U}d_k,\qquad T=\sum_{k\in U}d_k^2 .
\]
Our target is
\begin{equation}\label{eq:target}
 \sum_{k\in U}d_k q_k\ge q_i(1-h).
\end{equation}

Split $B$ according to $i$. Write $\xi=\{X\subseteq U:X+i\in B\}$
and $\eta=B_{\bar i}$. Since we trimmed $B$ exactly, we have
$\xi\subseteq\cR_i\subseteq D$, $x=[\xi]=x_i$, $z=[\eta]=1/2-x$.
Set
\begin{equation}\label{eq:pars}
 m=h-x,\quad l=h-u_i,\quad R=1/4-z,\quad
 N=\max(0,2h-1-m-l).
\end{equation}
Here $0\le l\le m\le h-1/4$, $z=1/2-h+m$, $R=h-m-1/4$,
and $q_i=2h-m-l-N$.

For $k\in U$ let
\[
 Y_k=\up\eta_k\ \text{in }2^U,\qquad
 G_k=\{X\in D:X+i\in\Gamma_k\}.
\]
Both are increasing families whose rows contain $k$. Define
\[
 L_k=z-[\eta_k]-[Y_k],\qquad B'_k=L_k-[Y_k\setminus D],\qquad
 \mu_k=d_k+[\xi_{\bar k}]-[G_k].
\]
The count $x_k$ includes $\eta_k$ and the lifts of $\xi_k$.
The count $u_k$ includes $Y_k$ and the lifts of the disjoint families
$Y_k\setminus D,G_k$. Therefore
\begin{equation}\label{eq:both}
 x_k+u_k\ge1/2+d_k-B'_k-\mu_k.
\end{equation}
We will bound sums of these losses over sets of directions. Both
faces matter because a direction with a large loss on one face
can receive extra weight from the other.

\subsection{Lower face}
For any $S\subseteq U$ with $1\le r=|S|\le4$ we claim
\begin{equation}\label{eq:lower}
 L_k\le z,\qquad (2^r-1)\sum_{k\in S}L_k\le rR .
\end{equation}
Let $a_b$ count rows of $\eta$ meeting $S$ in $b$ points and $c_b$
count pairs $(k,X)$ with $k\in S$, $X\in Y_k$ and $|X\cap S|=b$.
Then $ba_b\le c_b$. Also $(r-b)c_b\le b c_{b+1}$ for $1\le b<r$.
Indeed, add any missing point of $S$. Each resulting pair has at most
$b$ predecessors since the distinguished $k$ cannot be removed.
These give
\begin{equation}\label{eq:layers}
 r2^r\sum_{b=1}^r a_b\le(2^r-1)\sum_{b=1}^r(ba_b+c_b).
\end{equation}
Move the terms in $ba_b$ to the left. The remaining coefficients
$r2^r-(2^r-1)b$ are positive, so substitute $c_b/b$ for $a_b$.
The desired inequality becomes
\[
 \sum_{b=1}^r\left(r2^r-2(2^r-1)b\right)\binom rb
 \frac{c_b}{b\binom rb}\le0.
\]
The last fraction is nondecreasing. The bracket decreases with
binomially weighted sum zero, proving the sign by subtracting a
constant from the fractions at the crossing of the bracket.
Now $\sum b a_b=\sum_{k\in S}|\eta_k|$,
$\sum c_b=\sum_{k\in S}|Y_k|$, and $2^r a_0/M\le1/4$
by deleting $\{i\}\cup S$ in~\eqref{eq:local}. Rearranging
\eqref{eq:layers} proves~\eqref{eq:lower}.

For $j\in U$ and any $t\le L_j$, with $S\subseteq U\setminus\{j\}$
and $1\le r=|S|\le3$, we also have
\begin{equation}\label{eq:restricted}
 (2^r-1)\sum_{k\in S}\left(B'_k-\left((h-d_j)/2-t\right)\right)
 \le r(R-t).
\end{equation}
Restrict $\eta,Y_k$ to rows missing $j$, retaining the denominator
$M$. Denote their masses by $\alpha,y'_k$, and write
$b'_k=[\eta_{\bar j k}]$, $L'_k=\alpha-b'_k-y'_k$.
Then $2\alpha\ge z+L_j$ since $[Y_j]\ge[\eta_j]$.
The same layer count, now deleting $\{i,j\}\cup S$, gives
$(2^r-1)\sum_{k\in S}L'_k\le r(1/8-\alpha)$.
Adding $j$ shows $[Y_k]\ge2y'_k$, and at least
$y'_k-(h-d_j)/2$ of its mass lies outside $D$ on the lower section.
Using $b'_k\le y'_k$ and $z+t\le2\alpha$ gives
\[
 B'_k\le z-b'_k-3y'_k+(h-d_j)/2
 \le2L'_k-t+(h-d_j)/2.
\]
Sum and use $1/4-2\alpha\le R-t$.

\subsection{Upper face}
For every $S\subseteq U$,
\begin{equation}\label{eq:upper}
 \sum_{k\in S}(\mu_k-l)\le m-l .
\end{equation}
In fact $\mu_k=[D_k\setminus G_k]-[(D\setminus\xi)_{\bar k}]$.
The first term outside $\cR_i$ costs at most $l$. For the remaining
$X\in(\cR_i)_k\setminus G_k$, deleting $k$ leaves a row in $\cR_i$
since every witness in $B_i$ for $X+i\in\Gamma_i$ misses $k$.
If the result lies outside $\xi$, this injection is covered by the
negative term. Otherwise count $X$ itself in $\cR_i\setminus\xi$.
This last count can occur only once per row, since
$X\setminus\{k\}\in\xi$ witnesses $X\in G_b$ for every other $b\in X$.
The available mass is $[\cR_i\setminus\xi]=m-l$, as claimed.

In particular $\mu_j\le m$. Also
\begin{equation}\label{eq:indiv}
 -1/2\le\mu_j\le l+[\xi_{\bar j}]\le l+(h-d_j)/2.
\end{equation}
Indeed $\cR_i\setminus G_j$ lies in $D_{\bar j}$ or its copy with
$j$ added, so $u_i\le[G_j]+h-d_j$. The lower bound follows from
$[G_j]\le1/2$. For distinct $j,k$, put $b=[\xi_{\bar j}]$ and
$v=[D_{\bar j\bar k}]$. The four cells give
$d_j+d_k=2([D_{jk}]-v)\le1/2-2v$. Adding $j$ to rows in
$\xi_{\bar j k}$ shows $[G_k]\ge2(b-v)$, and interchanging the
marks gives $[\xi_{\bar k}]\le v+[G_j]/2$. Hence
\[
 \mu_k\le d_k+3v+d_j/2-3b/2-\mu_j/2 .
\]
Use $b\ge\mu_j-l$ and the bound on $v$ to obtain
\begin{equation}\label{eq:pair}
 2\mu_j+\mu_k\le 3/4-d_j-d_k/2+3l/2.
\end{equation}

\section{Geometry of the increasing family}\label{sec:geometry}
Choose $j$ maximizing $d=d_j$. Put
\[
 e=\min(d,1/2-d),\quad y=s-d,\quad V_h=h(1-h),\quad
 W=s/2+T-2V_h .
\]
Every other $d_k$ is at most $e$ by the four-cell count.
We have $d\le\min(h,1-h)$, $d^2\le T\le ds$, and
\begin{equation}\label{eq:profile}
 s\ge\phi(h),\qquad
 s\ge d+\tfrac12\big(\phi(h-d)+\phi(h+d)\big)
\end{equation}
by splitting at $j$, where the sections have densities $h-d,h+d$.

\begin{lemma}\label{lem:energy}
The following three inequalities hold simultaneously.
\begin{equation}\label{eq:energy}
 W\ge0,\qquad W\ge\phi(2d)/8-d/2+d^2,\qquad
 4W\ge s-3V_h+d^2.
\end{equation}
\end{lemma}
\begin{proof}
On a uniform cube expand a real function $g$ in the orthonormal basis
of products of signs $2X_k-1$, with $X_k$ the coordinate bits.
Write $\widehat g(S)$ for its coefficients and $E(g)$ for the sum of
squared differences along undirected edges divided by the cube size.
Flipping each coordinate reverses just the signs of terms containing it,
so $E(g)=2\sum_S |S|\widehat g(S)^2$. Thus
\[
 W(g):=E(g)/2+\sum_{|S|=1}\widehat g(S)^2-2\operatorname{Var}(g)
 =\sum_{|S|\ge3}(|S|-2)\widehat g(S)^2\ge0.
\]
For $f=\mathbf1_D$ we have $E(f)=s$, $\widehat f(\{k\})=d_k$,
so $W(f)=W$. Let $a=(f_1+f_0)/2$, $b=(f_1-f_0)/2$ on the sections
at $j$. Separating terms containing $j$ gives
$W=W(a)+E(b)/2-\operatorname{Var}(b)$.
The difference $2b$ is an indicator of density $2d$, with no
monotonicity required for its boundary bound. Thus
$E(b)\ge\phi(2d)/4$ and $\operatorname{Var}(b)=d/2-d^2$.

For the last estimate let $O=\sum_{|S|\ {\rm odd}}\widehat f(S)^2$.
Then $W\ge O-T$ and
\[
 2O=h-\E[f(X)f(U\setminus X)]\ge h-(h-d)(h+d)=V_h+d^2 .
\]
For the inequality, on opposite sections at $j$ an increasing function
is paired with a reflected increasing function. Their product expectation
is at most the product of their means. Indeed induct on the remaining
coordinates. If their original section means are $a_0\le a_1$ and
$b_0\le b_1$, induction gives the bound $(a_0b_1+a_1b_0)/2$, smaller
than the product of means by $(a_1-a_0)(b_1-b_0)/4$.
Substituting $T=W+2V_h-s/2$ into $W\ge O-T$ gives the result.
\end{proof}

\paragraph{Consequences of failure.}
Suppose~\eqref{eq:target} fails. The bounds $q_k\ge1/2$ and
$q_i\le\min(1,2h)$ give
\[
 s<2(1-h),\qquad s<4V_h .
\]
By Section~\ref{sec:reduction}, $h\ge2/3$ would give $s\ge2(1-h)$.
Thus $1/4\le h\le2/3$, $s\ge1/2$ and $0\le N\le1/3$.
For $d\le1/3$ we have $s\ge2d$. This follows at once up to $1/4$.
Otherwise $h-d$ and $1-h-d$ sum to $1-2d\le1/2$.
If each is at most $1/3$, their profile sum is at least
$2(1-2d)\ge2d$. If one is larger its profile alone is at least
$2d$ since its argument is at most $1-2d$. Use~\eqref{eq:profile}.
For $d\ge1/3$ both arguments are at most $1/3$, so $s+d\ge1$.
In this range $q_j=1$ would give a left side of~\eqref{eq:target}
at least $(s+d)/2\ge1/2\ge2V_h$, hence $q_j<1$.
In both ranges $y\ge e$.

\section{Allowing for the weight cap}\label{sec:cap}
The losses in~\eqref{eq:both} bound the uncapped weights. We now
modify them to cover $q_k=1$ without losing the subset estimates.
For $q_k<1$ set
\[
 U_k=\mu_k,\qquad
 A_k=\begin{cases}
 \min(L_j,d-\mu_j)&k=j,\\
 \min(B'_k,d_k-\mu_k)&k\ne j .
 \end{cases}
\]
For $q_k=1$ set
\[
 (A_k,U_k)=
 \begin{cases}
 (d_k-1/2,0)& d<1/3,\\
 (d_k-3/8,-1/8)& d\ge1/3 .
 \end{cases}
\]
In every case $q_k\ge1/2+d_k-A_k-U_k$, using also $q_k\ge1/2$.
Let
\[
 t=A_j,\qquad u=U_j,\qquad H_A=\sum_{k\in U}d_k A_k,\qquad
 J=\sum_{k\in U}d_k U_k.
\]
Then
\begin{equation}\label{eq:tu}
 -1/2\le t\le\min(z,R),\quad
 -1/2\le u\le\min(m,l+(h-d)/2),\quad t+u\le d.
\end{equation}
In fact $L_j\ge-1/2$ since $[Y_j]\le1/2$, and $\mu_j\le m\le5/12$.
The upper bounds follow from~\eqref{eq:lower}, \eqref{eq:upper}
and~\eqref{eq:indiv} or directly when $q_j=1$. Substitution of
$q_i=2h-m-l-N$ into the failed~\eqref{eq:target} yields
\begin{equation}\label{eq:failure}
 W+(1-h)(m+l+N)<H_A+J .
\end{equation}

\begin{lemma}\label{lem:cap}
Equations~\eqref{eq:lower} and~\eqref{eq:upper} hold for $A_k,U_k$
in place of $L_k,\mu_k$. For $d\ge1/3$,
\eqref{eq:pair} holds with $U_j,U_k$ at the chosen $j$, and
\eqref{eq:restricted} holds with $A_k$ in place of $B'_k$ at $t=A_j$.
\end{lemma}
\begin{proof}
For~\eqref{eq:upper} drop the capped terms since $U_k-l\le0$ there.
For~\eqref{eq:lower} each uncapped $A_k\le L_k$. Each capped
$A_k\le-1/6$, since for $d\ge1/3$ we have $q_j<1$ and $d_k\le1/6$
away from $j$. A set of $r=1,2,3$ uncapped terms sums to at most
$r\min(z,R/(2^r-1))\le r/(4\cdot 2^r)\le1/6$ by $z+R=1/4$.
Thus sets of at most four containing a capped term have nonpositive sum.

Now assume $d\ge1/3$. Only a capped $k\ne j$ needs attention
in~\eqref{eq:pair}. Its required upper bound is
\[
 3/4-d-d_k/2-2u+3l/2\ge5/8+d/4-5h/4\ge-1/8 ,
\]
using $d_k\le1/2-d$ and
$2u\le(h-1/4)/2+3(l+(h-d)/2)/2$.
Finally $t\le L_j$, and a capped $k$ has
$A_k\le1/8-d\le(h-d)/2-R$ since $R\le\min(1/4,h-1/4)$.
Its shifted term in~\eqref{eq:restricted} is at most $-(R-t)$.
The at most two uncapped terms left in such a set have shifted sum
at most $R-t$ by~\eqref{eq:restricted} on those terms.
\end{proof}

\section{A finite quadratic comparison}\label{sec:comparison}
We first turn the subset bounds into bounds for the weighted sums.
Apply~\eqref{eq:upper} to the positive excesses over $l$, reducing
the weight $d$ to $e$ and then restoring it. For $d\ge1/3$ also
sum~\eqref{eq:pair} against the remaining $d_k$. By Lemma~\ref{lem:cap},
\begin{align}
 J&\le J_m=(d-e)u+yl+em,\label{eq:jm}\\
 J&\le J_q=du+y(3/4-d-2u+3l/2)-(T-d^2)/2\qquad(d\ge1/3).
 \label{eq:jq}
\end{align}

For weights in $[0,e]$ of total $b_0\in[pe,(p+1)e]$, suppose every
sum of $p$ or $p+1$ entries of a vector is at most $C_p$ or $C_{p+1}$,
respectively. The weighted sum is at most
\[
 ((p+1)e-b_0)C_p+(b_0-pe)C_{p+1}.
\]
Indeed take the $p$ largest entries with sum $C$, and let $P$ be
the next largest. Subtract $P$, discard nonpositive terms, and bound
weights by $e$. Restoring $P$ gives $eC+(b_0-pe)P$. Now use
$C\le C_p$ and $C+P\le C_{p+1}$. When only $b_0\ge pe$ is known,
$P\le C/p$ gives the upper bound $b_0 C_p/p$.

Choose $k=1$ for $e\le y\le2e$, $k=2$ for $2e\le y\le3e$, or
$k=3$ for $3e\le y$. Overlaps are harmless. Put
\[
 a=\min\left(z,\frac R{2^{k+1}-1}\right),\qquad
 b=\min\left(z,\frac R{2^{k+2}-1}\right),\qquad
 f=(k+1)e-y,\quad g=y-ke .
\]
Use the rule with total $y+e$ on~\eqref{eq:lower} after reducing $d$
to $e$, taking $p=k+1$. For $d\ge1/3$ also use it with total $y$
on~\eqref{eq:restricted} off $j$, taking $p=k$. The number of
directions suffices since $n\ge7$. Lemma~\ref{lem:cap} gives
\begin{align}
 H_A&\le H_r=(d-e)t+
 \begin{cases}
 (k+1)fa+(k+2)gb & k<3,\\
 (y+e)a & k=3,
 \end{cases}\label{eq:hr}\\
 H_A&\le H_c=dt+y((h-d)/2-t)+(R-t)
 \begin{cases}
 \dfrac{kf}{2^k-1}+\dfrac{(k+1)g}{2^{k+1}-1}&k<3,\\
 y/7&k=3
 \end{cases}\label{eq:hc}
\end{align}
with~\eqref{eq:hc} used only for $d\ge1/3$.

\subsection{The margins}
There remain ten variables $h,d,s,m,l,N,t,u,a,b$.
Take any of the following lower bounds $L$ for $W$, where $\lambda$
is an affine lower bound for $\phi$ on the indicated range of $2d$.
\begin{equation}\label{eq:energies}
 0,\qquad (s-3V_h+d^2)/4,\qquad
 s/2+d^2-2V_h,\qquad \lambda(2d)/8-d/2+d^2 .
\end{equation}
They follow from Lemma~\ref{lem:energy} and $T\ge d^2$.
In $J_q$ substitute $T=L+2V_h-s/2$, which can only increase it.
Then every available margin
\begin{equation}\label{eq:margin}
 \mathcal M_{\alpha\beta L}
 =L+(1-h)(m+l+N)-H_\alpha-J_\beta ,
 \qquad\alpha\in\{r,c\},\quad\beta\in\{m,q\}
\end{equation}
is strictly negative by~\eqref{eq:failure}. Two nonnegative quadratics are
\begin{equation}\label{eq:costs}
 4V_h-s,\qquad s/2+ds-2V_h-L
\end{equation}
by failure and $T\le ds$.

\subsection{Checking the comparison}
Appendix~\ref{app:data} gives the rational data for the following
finite calculation. For convenience the same data are available in
\src{fc/quarter.json}{\texttt{quarter.json}}, with a
\src{fc/check_quarter.py}{rational checker}. Split $d$ at $1/4,1/3$,
take the three choices of $k$, and in the last range with $k=3$
split $s$ at $3/4$. These ten roots have respectively
\[
 \begin{array}{c|rrr|rrr|rrrr}
 \text{root}&01&02&03&11&12&13&21&22&23&24\\\hline
 \text{leaves}&17&27&14&10&9&1&12&42&9&1
 \end{array}
\]
Each binary split below a root compares one of $h,d,v=h-d,w=h+d$
with a rational number. Include equality on both sides. Use the
small-$d$ cap for $d<1/3$ and the large-$d$ cap from $1/3$ onwards.
The polynomials for each root can be checked on the closed ranges.

At each leaf the data specify an identity
\begin{equation}\label{eq:id}
 \sum A_i\mathcal M_i-\sum B_j P_jP'_j-\sum C_k Q_k=C,\qquad C\ge0 .
\end{equation}
The multipliers are positive integers. The factors $P_j,P'_j$ are
nonnegative affine expressions from the proved inequalities and the
ranges of $h,d,v,w$ at that leaf. Each $Q_k$ is from~\eqref{eq:costs}.
The verification consists of the following operations on rationals.
\begin{enumerate}
\item Intersect $1/4\le h\le2/3$, $d\le h$, $d\le1-h$ and the root
interval for $d$ with the chosen half-planes. Intersect each pair of
nonparallel bounding lines and keep the feasible intersections.
Their extrema give the ranges of $h,d,v,w,2d$ since this is a bounded
polygon. The list is nonempty in each case.
\item For each affine lower bound used at one of these arguments,
compute the following lower approximation to $\phi(x)$.
Use~\eqref{eq:phi} eight times, each time reflecting first to
$[0,1/2]$. Reflect once more and bound the remaining profile by
$\min(2x,1-x)$ at that argument. The resulting continuous function
of the initial $x$ is affine between consecutive multiples of
$1/1536$, since $1536=6\cdot2^8$. Test the line at both endpoints
and all intervening multiples. All 58 indexed lines pass on each
interval where they are used.
\item Expand the terms of~\eqref{eq:id}, collecting the constant,
the ten linear coefficients and the 55 quadratic coefficients,
including squares. The 142 identities have 3,646 positive multipliers.
All nonconstant coefficients cancel and all constants agree with
the listed values. Of these, 29 are zero. All 17 identities without a
margin have positive constant.
\end{enumerate}
Thus~\eqref{eq:id} contradicts failure in every case. This proves
\eqref{eq:target}, completing Proposition~\ref{prop:local} and
Theorem~\ref{thm:fc}.

For example, the first leaf of root 01 has $h,w\le1/2$, $v\le1/4$,
$d\le1/8$, so $v\ge1/8$. The lines at $v,w$ are $v+1/4,1/2$.
Here $e=d$, $k=1$, and the entire identity is
\[
 -4(1/8-d)-(v-1/8)-2(3d-s)
 -2\left(s-d-\frac{v+1/4+1/2}{2}\right)=3/8 .
\]
Every parenthesis is nonnegative under the hypotheses for the leaf,
so this region is impossible even before using any margin.

\section{Classification without a strict majority}\label{sec:class}
Assume the hypotheses of Theorem~\ref{thm:class}. If $\ep\notin H$,
then $\rho_V(\gen H)>1/4$ and~\eqref{eq:goal} gives a strict majority.
Thus $\ep\in H$. For an internal singleton the injection adding its
column is onto, by the assumed frequency bound. Both addition and
deletion preserve $H$, proving free variation on $F$. In particular
$\rho_R(H)=\rho_V(H)$ for $R=V\setminus F$.

For an internal pair $B$ the injection adding both columns to rows
missing both is also onto. Indeed the sum of the two imbalances equals
twice the count with both minus twice the count with neither, and
is nonpositive. For any $X\in H$, first form $X\cup B$ and use
surjectivity to obtain $X\setminus B\in H$. Consequently, for a set
$S$ of marks containing $B$,
\[
 |H\cap 2^S|\le4|H\cap 2^{S\setminus B}|.
\]
When $S$ has no internal singleton the inequality is strict, since
the fibre over $\ep$ lacks both singletons.

We first show that on any set $S$ of marks with no internal singleton
and density above $1/4$, either $|S|\le1$ or $S$ is a pair in $H$.
Induct on $|S|$. For $|S|\ge2$ the strict-majority implication of
Section~\ref{sec:reduction} forces a pair $B$. Apply induction to
$W=S\setminus B$. If $|W|\le1$, every internal row on $S$ lies in
$B$ since its difference with $B$ belongs to $H$. Otherwise $W$ is
a pair in $H$, so removing $W$ shows that each row's intersection
with $B$ belongs to $H$. In either case this intersection is $\ep$
or $B$. If $W\ne\ep$, induction gives $\rho_W(H)\le1/2$, whence
$|H\cap 2^S|\le2|H\cap 2^W|\le 2^{|W|}$, a contradiction.
This proves the assertion.

At equality on $R$, if a pair occurs, deleting it raises the density
strictly and leaves at most two marks. Without a pair,
Section~\ref{sec:reduction} rules out five or more marks. Thus
$|R|\le4$. For $|R|\le2$ the absence of singletons gives the list
directly. For $|R|=3,4$ the density must be exactly $1/4$, leaving
two or four rows respectively. In dimension four any pair forces its
complement by deletion and the preceding induction, and their union
is full. With no pair there are at least two triples, whose union is
also full. This proves necessity and Corollary~\ref{cor:gap}.

\section{Examples and sharpness}\label{sec:examples}
We abbreviate a set by listing its elements. Each entry of
Theorem~\ref{thm:class} except the last is realized by taking just the
listed rows on the residual marks and multiplying by $2^F$.
For the last, take four marks $a,b,c,d$ and five exterior labels
$1,\ldots,5$. Use the following families of marked parts for each
specified set of missing labels. Omit all other exteriors.
\begin{center}
\begin{tabular}{ll}
\toprule
Missing labels & Allowed marked parts\\
\midrule
$12345$ & $\ep,abc,abd,abcd$\\
$\ep$ & $2^{abcd}$\\
$1$ & $2^{abc}\cup\{abd,abcd\}$\\
$2$ & $2^{abd}\cup\{abc,abcd\}$\\
Nonempty proper subset of $345$ & $\ep,c,d,cd,abc,abd,abcd$\\
\bottomrule
\end{tabular}
\end{center}
Unions intersect the missing-label sets. Each displayed family is
union-closed and stable under union with the internal rows. Different
groups in the last three lines have disjoint missing-label sets.
Within the last line any nonempty intersection stays in that line.
Thus the whole family is union-closed. It has $4+16+20+6\cdot7=82$
rows, with each mark in 41. Multiplying by a full cube supplies the
free columns. This completes Theorem~\ref{thm:class}.

For failure of completeness at the boundary in dimensions two to four,
take respectively
\[
 \{\ep\},\qquad \{\ep,abc\},\qquad P=\{\ep,abc,abd,abcd\}.
\]
In the first case the family itself suffices. In the second, use
three labels, one per mark. With no labels take the prescribed rows.
With the label of $i$ alone allow all marked parts omitting $i$,
together with $abc$. With at least two labels allow the full cube.
The family is union-closed and has 49 rows with each mark in 24.

For the last case put $T_i=2^{V\setminus\{i\}}\cup\up P_i$
on $V=abcd$. These families contain $P$ and are union-closed.
In the order $a,b,c,d$, their imbalances $2|(T_i)_j|-|T_i|$ are
the rows of
\[
 \begin{pmatrix}
 -5&3&1&1\\3&-5&1&1\\2&2&-6&0\\2&2&0&-6
 \end{pmatrix}.
\]
Take distinct labels for eight copies each of $T_a,T_b$ and three each
of $T_c,T_d$. With no labels use $P$, with one label its assigned
family, and with at least two labels the full cube. This is union-closed
by containment and union closure in each group. The marked imbalances
are $(2,2,0,0)$ plus the indicated combination of the matrix rows,
giving $(-2,-2,-2,-2)$. Thus all three examples fail completeness.

\section{Verification and provenance}\label{sec:verify}
All repository links use the \tree{} at revision
\href{https://github.com/shenhuang343/frankl/commit/\rev}{\texttt{782435c10c801c82}}.
The \src{fc/quarter.md}{quarter proof}, \src{fc/endpoint.md}{endpoint
proof}, \src{fc/atoms.md}{strict inequality} and
\src{fc/verification.md}{verification guide} give more detail.

The following Lean 4 declarations are in the \texttt{Frankl} namespace.
\begin{center}\small
\begin{tabular}{lll}
\toprule
Result & Declaration & Module\\\midrule
Above a quarter & \texttt{QuarterFC.union\_quarter} & \sid{FourthDensity}\\
From five marks & \texttt{EndpointFC.inclusive\_unions} & \sid{SharpQuarter}\\
Augmentation & \texttt{QuarterFC.augmented\_fc} & \sid{FourthDensity}\\
Necessary form & \texttt{EndpointFC.trace\_product} & \sid{QuarterProduct}\\
\bottomrule
\end{tabular}
\end{center}
These implications use
finite sets in an ambient type with decidable equality. They require
no additional numerical hypotheses or external certificate files.
The formal route uses earlier density results for small dimensions
above a quarter, then treats the endpoint. The reduction in
Section~\ref{sec:reduction} trims to equality from the start. The kernel proof includes
the comparisons in Section~\ref{sec:comparison}. Its energy arguments
use section induction. The constructions in Section~\ref{sec:examples}
are given directly here. The small failures also have proofs in
\sid{FourthSharp} with an infinite supply of labels.

From the repository root, using the pinned Lean toolchain and Python
3.10 or later, run
\begin{verbatim}
(cd formal && lake exe cache get && lake build Frankl.QuarterProduct \
    Frankl.FourthSharp)
set -eo pipefail
python3 -IBS fc/check_quarter.py | diff -u fc/check_quarter.txt -
python3 -IBS fc/check_endpoint.py | diff -u fc/check_endpoint.txt -
\end{verbatim}
The \src{fc/check_quarter.py}{first checker} compares exact coefficients
and tests the supporting lines. The \src{fc/check_endpoint.py}{second}
enumerates 168 and 7,581 increasing families in four and five dimensions.
It checks 13,184 and 63,001 relaxed inequalities respectively, and
verifies the 82-row example by pairwise unions and direct counting.
These computations provide additional checks. Neither checker
supplies input to Lean.

\paragraph{AI disclosure.}
OpenAI Codex developed the arguments and generated most of the
exposition, formal proofs and computational checks in this project.
Shenhao Huang has only a partial understanding of the arguments.
The preprint has had no independent human peer review.

\clearpage
\appendix
\section{Data for the quadratic identities}\label{app:data}
The following text is a compact rendering of the entire
\src{fc/quarter.json}{certificate}. Whitespace separates tokens.
A token $i[m,b]$ specifies the line $\lambda_i(x)=mx+b$.
Each \texttt{\#} starts one root. Its first digit $0,1,2$ selects
successive $d$-intervals with endpoints $0,1/4,1/3,1/2$. Its second
digit selects $k$, with 3 and 4 in the last interval both selecting
$k=3$ and imposing $s\le3/4$ and $s\ge3/4$ respectively. Read a
tree in prefix order. A token such as \texttt{h1/2} gives the split at
$h=1/2$, followed recursively by the lower and upper trees, in that
order. The other split variables are $d$, $v=h-d$, $w=h+d$.

A leaf starts with \texttt{=} followed immediately by the constant
$C$ of~\eqref{eq:id}. It ends with a period. Each intervening token
begins with a positive integer multiplier followed by its term.
Only margins have positive sign. The codes for $L$ in~\eqref{eq:energies}
are \texttt{e}, \texttt{f}, \texttt{g}, and \texttt{y}$i$ respectively,
the last using $\lambda_i$. Write $X$ for such a code.
\begin{itemize}
\item \texttt{@}$\alpha\beta X$ means $\mathcal M_{\alpha\beta L}$
from~\eqref{eq:margin}. For instance \texttt{12@rmf} gives multiplier
12 on the margin using $H_r,J_m$ and the reflection bound.
\item \texttt{r}$X$ means the second quadratic of~\eqref{eq:costs}.
\item Otherwise concatenate two factor codes to give a product.
The factors \texttt{h}$i$ and \texttt{s}$i$\texttt{\_}$j$ denote
$s-\lambda_i(h)$ and $s-d-(\lambda_i(v)+\lambda_j(w))/2$.
Other factors have single-letter codes as follows.
\end{itemize}
\begin{center}\small
\begin{tabular}{ll ll ll}
\toprule
Code & Factor & Code & Factor & Code & Factor\\
\midrule
\texttt{A}&$1$&\texttt{M}&$m-l$&\texttt{Y}&$d-t-u$\\
\texttt{B}&$h-1/4$&\texttt{N}&$z$&\texttt{Z}&$y-ke$\\
\texttt{C}&$2/3-h$&\texttt{O}&$R$&\texttt{a}&$a$\\
\texttt{D}&$e$&\texttt{P}&$N$&\texttt{b}&$z-a$\\
\texttt{E}&$d-e$&\texttt{Q}&$1/3-N$&\texttt{c}&$R-(2^{k+1}-1)a$\\
\texttt{F}&$h-d$&\texttt{R}&$N+1-2h+m+l$&\texttt{d}&$(k+1)e-y$\\
\texttt{G}&$1-h-d$&\texttt{S}&$t+1/2$&\texttt{e}&$b$\\
\texttt{H}&$s-1/2$&\texttt{T}&$z-t$&\texttt{f}&$z-b$\\
\texttt{I}&$2(1-h)-s$&\texttt{U}&$R-t$&\texttt{g}&$R-(2^{k+2}-1)b$\\
\texttt{J}&$s-2d$&\texttt{V}&$u+1/2$&\texttt{i}&$a-b$\\
\texttt{K}&$m$&\texttt{W}&$l+(h-d)/2-u$&\texttt{j}&$|3/4-s|$\\
\texttt{L}&$l$&\texttt{X}&$m-u$&&\\
\bottomrule
\end{tabular}
\end{center}
Use \texttt{J} only in the first two $d$-ranges, \texttt{d} through
\texttt{i} only for $k<3$, and \texttt{j} only at roots 23 and 24,
taking $3/4-s$ and $s-3/4$ respectively. Finally the pairs of codes
\texttt{kl}, \texttt{mn}, \texttt{op}, \texttt{qt} give the lower and
upper slacks at the polygon extrema of $h,d,v,w$, respectively.
For example \texttt{n} is the maximum of $d$ on the polygon minus $d$.

\clearpage
\begingroup
\fontsize{7.6}{9.1}\selectfont
\begin{verbatim}
1[1,0] 2[3,0] 3[0,1/2] 4[-1,1] 6[2,0] 7[1,1/4] 9[1,1/4] 10[-3,3] 11[3,-1/4] 15[-2,2] 17[-1,5/4] 19[0,5/8]
   21[-1,5/4] 22[2,1/8] 25[4,0] 26[2,1/8] 28[1,5/16] 31[-3,2] 32[-3,11/4] 38[2,1/8] 40[0,5/8] 45[-2,17/8]
   52[-2,3/2] 53[-4,4] 54[-2,17/8] 56[3,1/16] 60[-1,17/16] 62[-1,21/16] 64[5,0] 69[-1,17/16] 71[3,-1]
   74[2,1/32] 79[4,-1/2] 86[-3,7/4] 102[2,-1/2] 107[-3,49/16] 117[-1,3/4] 120[0,21/32] 122[-5,5] 127[1,1/16]
   128[4,1/32] 142[-2,65/32] 145[6,0] 155[-2,11/8] 156[-4,5/2] 160[2,-1] 161[-4,7/2] 186[3,-1/2] 213[1,-1/4]
   254[2,-1/8] 255[-6,6] 265[2,-5/8] 269[5,1/64] 289[1,17/64] 296[-3,177/64] 319[-5,17/4] 389[-2,15/8]
   469[2,-15/128]

#01 h1/2 w1/2 v1/4 d1/8 =3/8 4nA 1oA 2Ad 2As7_3 .
v1/8 d3/16 =1/16 6nA 1oA 2Ad 2As22_4 .
=0 96kt 1008mc 2352me 264nK 243ot 168pi 24ps2_52 84tA 816tO 24tZ 168ti 107AK 168AP 168IL 168MZ 1152KO 336KQ
   120Kd 672Ki 1056Oc 60Og 336Pa 336Pb 36Sg 36Ug 48Zg 3840ac 11520ee 23040ei 11520ii 672is2_52 12@rmf
   324@rmy4 .
=1/8 3oA 3tA 2Ad 2As7_4 .
=1/4 2nA 1Ad 1As3_3 .
v1/4 h3/8 v1/8 h1/3 h7/24 =0 1160064ki 457920lL 45970848le 1556928mM 640440nH 367632nZ 6879384oe 589680pq
   231228pK 3286848pc 519336pg 19106460qe 386688tc 1349559AK 580032AP 1740096CP 1008072Ds25_71 641088IL
   1099008Ld 5592984KO 307144Sg 307144Tg 5900128cc 33250760ce 35400768ci 46651128ee 99752280ei 217512fs25_71
   217512gh11 53101152ii 3480192is25_71 1225584@rmf 514512@rmy52 .
=4529/16 2085AM 7830AK 25515AP 645Ah19 4419As22_102 12000HM 2456Hh19 23040IL 23040IK 12240IP 1800Is22_102
   17520Ld 3120Kd 720Pd 10800Ph6 2160Rs22_102 21600Zg 2232Zh19 33600cd 6928dd 11472ds22_102 1656h6s22_102
   29952@rmf 20448@rmy4 .
=125/4 560pp 102pA 112pH 112pI 128pR 18tA 320tR 464AK 1057AP 688As7_40 40GP 464HM 896IL 896IK 656IP 208MZ
   448Ld 880Ps7_40 224Rd 960Zg 64bd 1472cd 2240@rmf .
=7875/4 20160lR 40068oA 22176oF 8568ps7_1 17136tt 25200AK 70920AP 28972Ad 75033As7_1 22176HM 61152IL 59808IK
   34560IP 2016Id 6552Is7_1 29568MZ 1344Ms7_1 51840Ps7_1 9600Qd 26880Rd 60480Zg 94080cd 4536s7_1s7_1
   141120@rmf .
w5/8 =70875/4 232680kA 310800oo 20760ps7_1 227360tR 272400AK 661080AP 132300Ad 524085As7_1 240864HM 3360Hd
   505728IL 491712IK 265440IP 24120Is7_1 135552MZ 14016Ms7_1 172800Ld 466560Ps7_1 246400Rd 45280Rs7_1
   544320Zg 846720cd 27480s7_1s7_1 1270080@rmf .
h7/16 =2925/16 216ko 5472kq 8541nA 3276oo 336AM 1620AK 5670AP 2978Ad 7506As7_40 2292HM 6336IL 6336IK 5040IP
   2484MZ 432Ld 5184Ps7_40 1416Qd 2424Rd 864Rs7_40 5616Zg 8736cd 13104@rmf .
=0 3194nA 3232nF 2496ng 144og 920ps3_21 8316tL 1524tK 2772AP 796Ad 2121Af 3064As3_21 5544HP 3192Hs3_21 5544IP
   368Id 5376If 3560Is3_21 5544Ms3_21 3600Ld 96Os3_21 1944Qd 1944Rd 2736Zg 7392cd 2784gs3_21 11088@rmf .
=0 34200ng 54336oF 178368oI 108972oQ 25200og 92628pP 118560ps3_3 201600tL 201600tR 178443AP 6019Ad 103950Af
   121245As3_3 102624Id 88200If 120960Is3_3 201600Ms3_3 69600Ld 64800Os3_3 132000Qd 132000Rd 100800Zg
   268800cd 18336dd 84600gs3_3 403200@rmf .
v1/2 w2/3 =1/3 1nA 1Ad 1As4_1 .
h7/12 =0 112kh102 8nA 504oM 252oZ 324og 693AP 189Af 298As3_3 504GP 294IP 1638If 532Is3_15 1512Ms3_15 336Ld
   462Ph102 168Rd 504Zg 72bd 1320cd 84dh102 126fh102 396gs3_3 180gs3_15 616h102s3_15 2016@rmf .
=189/8 3888no 216ng 1104qI 216tg 2878AI 672AM 2016AP 1443Ad 504Af 6261As4_17 1344IL 384IK 2016IR 468Ih21
   24Is4_15 672Mh1 1728Ld 2016Ph1 288Qd 288Rd 396Zd 2232Zg 4032cd 504fh1 288gs4_17 888h1s4_17 6048@rmf .
=1/3 4nA 1oA 2Ad 2As1_3 .
#02 h1/2 w1/2 v1/4 d1/8 =55/2 774nA 78oA 240oI 176oh9 183Ad 82Id 80Is7_3 18dd 20dh9 288ry6 .
v1/8 d3/16 =582349/8 136060pq 155550pA 983958pd 55840tZ 545520AM 318220AK 2386650AP 1091040HM 2386650IL
   2227540IK 1193325IP 204570MJ 1091040Ld 159110Kh6 1193325Ph6 1272880Zg 2045700cd 2828dd 233380ds22_4
   27624h6s22_4 202928s22_4s22_4 28852ry9 4773300@rmy9 .
=71487/8 336369oZ 50040ph6 139533tA 16620tI 154080AM 71904AK 539280AP 570096IL 472512IK 269640IP 29871IZ
   138672MJ 123264Ms2_52 246528Ld 35952Kh6 269640Ph6 11745Zd 287616Zg 462240cd 17978h6s2_52 23638s2_52s2_52
   209610@rmf 868950@rmy4 .
=350607/8 155592oo 102432oZ 322344qt 76401tA 14448td 609600AM 177800AK 1333500AP 1844040IL 1285240IK
   1066800IP 137160MJ 487680Mh9 731520Ld 142240Kh9 1066800Ph9 853440Zg 1371600cd 200064dd 401280dh9
   201216s7_4s7_4 83376ry9 3200400@rmy9 .
=57/4 166nA 56op 44oI 48oJ 28tA 49Ad 18Id 20Is3_3 2dd 72ry6 .
v1/4 h3/8 v1/8 =8 528qq 6AM 408AK 1680AP 32AZ 336As2_1 420HM 1578IL 1578IK 840IP 69Is2_1 1248MJ 216Ld 736OZ
   738Ps2_1 102Rs2_1 896Zg 192ZJ 1440cd 240ds2_1 117s2_1s2_1 2240@rmf 1120@rmy4 .
d3/16 =15764535/8 8601080lR 3420240nI 45559236pP 15096160qs7_102 14732275AM 12847950AK 81307735AP 42312500HM
   10152560Hs7_102 75360260IL 75360260IK 30372824IP 6305280MJ 37249560Ld 29610424Ps7_102 762400Rs7_102
   42790720Zg 68770800cd 18452320dd 10353960dh19 18425040ds7_102 174120h19h19 1577440ry9 160465200@rmy9 .
=530673 28179632oo 8622640oO 13067600oZ 7933328oh19 12998089AM 9457760AK 60984000AP 15820168As26_1 27909128HM
   62964252IL 58652932IK 34151040IP 9359792Is26_1 9594572MJ 26990912Ld 4878720Pd 38417616Ps26_1 612144Rs26_1
   33825792Zg 54362880cd 3626896ds26_1 12986688h19h19 88957440@rmf 37889280@rmy4 .
w5/8 d3/16 =2457/4 4263nA 96nI 2776ot 2688pR 48pd 2600tF 2448AM 4032AK 12672AP 2361As3_1 27648GP 8928HM
   21312HP 5472Hs3_1 28896IL 28896IK 15072IP 16416MJ 6240Rd 16128Zg 25920cd 3432dd 8904dh19 60480@rmy9 .
=2367/32 4336ll 5338pp 1504pP 2216pd 2330tt 1314tR 2216td 2309AM 1698AK 6705AP 5645As7_40 6316HM 9456HP
   10588IL 10588IK 9836IP 220MJ 5936Ld 380Rs7_40 6048Zg 9720cd 20016@rmf 2664@rmy4 .
h7/16 =14553/8 130480ll 31536lR 99040ld 127540pp 1504pP 61460qq 54869AM 41118AK 155187AP 145586As7_40
   150856HM 267000HP 270760IL 270760IK 270008IP 23872MJ 132080Ld 3008Rs7_40 153216Zg 246240cd 514080@rmf
   60480@rmy4 .
w2/3 =5515/8 3038pA 16264pH 11808pR 12760pd 10080tt 616AM 9636AK 28992AP 10137As117_1 11808GP 18944HM 40272HP
   46176IL 46176IK 40272IP 584Is117_1 31904MJ 7136Ld 21536Os117_1 27776Zg 44640cd 584dd 44928@rmf 59232@rmy19
   .
=0 84lL 420lP 180mc 84nn 126nN 2670ne 570ng 840ni 21pp 42pL 420pc 1314pe 294pf 180pg 210ps3_15 210ts3_15
   126MZ 294Ms3_15 600Kc 280PS 280PU 280Pe 280Pf 525bb 4200be 4200bi 75cc 420cs3_15 2520es3_15 4200is3_15
   420@rmf .
d1/8 =15/2 120nA 16op 2oA 16oI 30Ad 24Fs3_1 5Id 6Ih4 1dd 36ry6 .
w5/8 =80535 581504nI 211456oI 124200oQ 154512tA 455304AM 475776AK 3577635AP 237112As9_1 1386384HM 396480Hs9_1
   3859072IL 3859072IK 2354040IP 1720672MJ 431648Ld 2885864Ps9_1 743280Rd 211456Rs9_1 2114560Zg 3398400cd
   741344dd 154848dh4 982976ds9_1 7929600@rmy9 .
d3/16 =19656 545328nA 34944ot 90488AM 107520AK 695745AP 47328Ad 159600As9_40 531144GP 288496HM 254520Hd
   113344Hs9_40 953344IL 953344IK 516576IP 519712MJ 5600Ld 684784Ps9_40 225552Rd 57344Rs9_40 516096Zg
   829440cd 118776dd 22400h52s9_40 1935360@rmy9 .
w2/3 =9175/12 1406nA 240nI 1690oA 1488tI 17280AM 5040AK 37800AP 1717As11_1 432Hs11_1 49536IL 28416IK 20160IP
   3456MJ 10560Ms11_1 18432Ld 18816Ps11_1 1344Rs11_1 21504Zg 34560cd 5040dd 9648ds11_1 4176h60s11_1
   80640@rmy9 .
=0 530lo 2120lL 2120lP 530lZ 1220mc 530no 5080ne 1960ng 106ns6_15 17400oa 320og 848ps6_15 4800ti 742ts6_15
   1060MZ 1060Ms6_15 1800Kc 4240Pc 33920Pe 4240Pf 29680Pi 2438bb 212bd 26408be 863bg 13463bi 225cc
   26288es6_15 1908gs6_15 6148is6_15 2120@rmf .
v1/2 w2/3 =1/6 2nA 1Ad 1As4_1 .
h7/12 d1/6 =177 7392nA 1200oh102 836tA 1823Ad 222Id 528Is4_15 156dd 186dh102 336h102s4_15 2496ry6 .
=0 630kl 18kc 2544ke 504lP 42lb 252ls9_3 378mc 126nn 2562ni 504oM 201og 210pb 252Cs9_15 252Ib 252Ms9_3
   252Ms9_15 13440Pe 840Pf 840Pg 1176as9_3 224bb 3584be 224bg 224bi 1848es9_15 93gs9_3 159gs9_15 84is9_3
   504@rmf .
d1/6 =12 852nA 264oh1 12pd 60qI 23AI 177Ad 240BI 24dd 24dh1 432ry6 .
w5/6 =8 225kI 264oI 1152AP 108Ab 560As4_3 216Hb 969IL 969IK 393IP 759IR 219Ih21 1728MJ 1152Ph1 864Zg 864Zi
   648bd 1296cd 99dd 132dh1 252h1h1 2496@rmf 960@rmy4 .
h5/8 =141 5815lA 188lH 2560lR 9344AP 1453AZ 1680Ab 1303As9_10 1920HM 16768HP 564HZ 9212Hs9_10 16768IR 192Ic
   11280Is4_10 1280MZ 16128MJ 9088Zg 8064Zi 1504ZJ 6816bd 13536cd 384cs9_10 36096@rmf .
d5/24 =1215 13446oh1 130005AI 92990As52_10 9909Fh1 10680Gs52_10 5000Is52_10 2400dd 2370dh1 4970h1s52_10
   43740ry4 .
=124905/8 270392oo 13200qc 472175AI 1332320AP 166320Ab 285161As19_10 812165As19_17 666160IL 571120IK
   1332320IR 682336Is19_10 1998480MJ 1332320Ph1 38928ZZ 1000560Zg 979440Zi 750420bd 166320bh1 1496660cd
   7040cs19_10 189248ds19_10 328696h1s19_10 503960h1s19_17 3996960@rmf .
=6 116oA 12oJ 128oh1 28qI 71AI 12Ad 124BI 12dd 12dh1 216ry6 .
#03 h1/2 w1/2 =21/2 1032nH 96oH 248oZ 276pK 782pP 246tA 138tR 588ts1_3 276AK 1426AP 13AZ 138Ac 276Hc 2024IL
   1840IK 1288IP 16IZ 92MZ 1932MJ 92Ms1_3 1288Ps1_3 16ZZ 2028rf 4140@rmf .
v1/4 h3/8 =45/4 630lA 768lH 816lR 48lh9 704oZ 1020AK 5641AP 408Ac 816Hc 5967IL 5457IK 3278IP 352IZ 102MZ
   5831MJ 340Ms6_1 1052Ph9 2544Ps6_1 318QZ 352ZZ 2112ry3 7872@rmf 4368@rmy3 .
w5/8 d3/16 =81/2 896nZ 480pq 68pA 336pD 368pH 184pR 352tt 276AK 1426AP 184Ac 184GP 138HM 2576HP 368Hc 2691IL
   2645IK 2576IP 2599MJ 92Ms3_1 184KJ 528rf 1200@rmf 4320@rmy9 .
=7119/2 46424oZ 14400pR 15056ps7_40 26325tA 4296tI 14400tR 32400AK 117000AP 14400Ac 17216FZ 201600HP 28800Hc
   205920IL 197280IK 201600IP 29304IZ 2880MZ 205920MJ 17280Ms7_40 6232ZZ 23072s7_40s7_40 105984@rmf
   326016@rmy4 .
=2835/8 4104pp 3168pA 936pI 3168pR 2640AK 12936AP 1357AZ 1584Ac 2112FL 3464FZ 528HM 21120HP 3168Hc 23232IL
   22176IK 22176IP 3256IZ 24288MJ 528PJ 528RZ 1078ZZ 2178s7_21s7_21 16416@rmf 31104@rmy4 .
d1/8 =1855/4 896lK 5248nA 13824nH 6656nJ 48pK 16384pP 48pc 8192AP 1009Ab 1025Ac 16384GP 1088Hb 2016Hc 16384IL
   16416IK 16384MJ 32Ks3_1 960bh4 32cs3_1 20480rf 32768@rmf .
w5/8 =14169/4 309024mp 96032ot 223560pP 74520pb 10512tF 12208tI 91024tZ 49680AK 391230AP 28587Ac 50964Hc
   447120IL 388176IK 223560IP 18000Ib 447120MJ 19872KZ 223560Ps9_1 2484cJ 7368ch4 78816rf 179040@rmf
   715200@rmy9 .
d3/16 =8073/4 558720mm 10080pp 102656pP 5760pb 10848qq 4608ts9_40 432AK 256640AP 20283Ab 19131Ac 34176Hb
   38400Hc 307968IL 304896IK 205312IP 307968MJ 1536KZ 205312Ps9_40 192cJ 192ch52 4608rf 46848@rmf 569088@rmy9
   .
=10371591/4 37075968lR 28584960ps6_21 11308944AK 213186816AP 10149080AZ 24156585Ab 16441449Ac 48578560FZ
   37075968Hc 263651328IL 239857152IK 216276480IP 28801280IZ 14582880Ib 6179328MZ 269830656MJ 16478208Ms6_21
   43255296PJ 173021184Ps6_21 13779200ZZ 972192ch52 15022080s6_21s6_21 164413440@rmf 391726080@rmy4 .
v1/2 w2/3 =10/3 33kt 156kI 39no 66ns4_1 12ot 36ts4_1 144AP 18Ab 24Bc 36Hc 192IL 96IP 168Ib 192MJ 96Ph102
   12bh102 102rf 206@rmf 178@rmy6 .
h7/12 =0 340kI 220kh102 840AP 105Ab 70Ac 90As3_15 448FM 560IP 2030Ib 540Is3_15 448MZ 1792Ms3_15 560Ph102 40ZZ
   70bh102 280cs3_15 500h102s3_15 320rf 2240@rmf .
d1/6 =3300 15840kp 9900nZ 25155qI 174720AP 21840Ab 16380Ac 2903BI 32032Hc 219405IL 207757IK 132045IP 42675IR
   17235Is52_15 262080MJ 174720Ph1 17235ZZ 21840bh1 1456ch21 155700ry6 486000@rmf 38160@rmy6 .
=1360 56462kI 26260oI 5040oZ 61440AP 7680Ab 5760Ac 14640FZ 11264Hc 32397IL 28301IK 1677IP 59763IR 13100Is4_17
   92160MJ 61440Ph1 2460ZZ 7680bh1 512ch21 10640h1h1 88320@rmf 96000@rmy4 .
=3 106oA 6oJ 112oh1 62qI 67AI 44BI 6IJ 6ZZ 144rf 72ry6 .
#11 h1/2 h3/8 h1/3 =0 88800lL 635040le 181440mU 172800mW 8640mX 82080nL 97440nK 109080oo 356160pK 44880ps25_1
   44880ts25_1 30160AL 48195AP 3240Cg 4860Gg 89760HM 960IL 103680KO 90720KQ 79380Pf 11340Qg 517440as25_1
   45840bs25_1 60480cd 103680cg 157200cs25_1 5080320ee 1036800eg 311040gi 5832gJ 33048gs25_1 90720@rmf .
=5796 120848AM 331200AK 1491481AP 88592Ad 312576As2_40 1787296EL 641504EK 3091200EU 3091200EX 73152Ed
   961920Es2_40 1062208HM 1324800Hg 1545600IL 1545600IK 823908IP 639744Is2_40 230784Ld 114260PJ 962256Ps2_40
   252608Rd 2060800cd 89088JJ 550656Jh4 2558976@rmf 532224@rmy1 .
w3/4 h7/16 =225/16 432ko 144kq 180qq 108AK 336AP 257Ad 666As38_21 396ET 576EU 972EX 36EY 336GP 432Hg 504IL
   504IK 336IP 504MJ 336Qd 180bd 612cd 1008@rmf .
=0 18654lh52 87516pL 11880pT 6396pW 5241ph52 7824tR 11880tS 6396tV 5241tJ 40596AP 38212Ad 24150Af 85503As7_15
   35442ET 24858EU 65784EW 43740EY 30816GP 22080Hg 38640IP 48300If 28368Ms7_15 86784Ld 39408Qd 768Rd 77280cd
   6900gJ 27600gs7_15 115920@rmf .
=0 16848pL 936pR 17856pT 10296pW 8068qA 864qI 9384qQ 7560qU 10296qY 11496AP 3763Ad 8505Af 15570As7_3 864EL
   3456ET 11016EW 1215Eg 5904EY 5589Hg 8448IP 1728Ms7_3 23760Ld 8448Qd 1728Vd 1728Wd 6156bd 16092cd 1215gh52
   4860gs7_3 27216@rmf .
h7/12 =0 3568kM 3504kh102 2672qM 990qg 3780AP 576Ad 945Af 630As3_17 1353As7_17 3960ET 1696EU 5656EW 112Ed
   270Eg 112EJ 4424EY 2520Hg 2520IP 8820If 2796Is3_17 7680Ms3_17 2400Ld 2520Ph102 6720cd 3060gs3_17
   2796h102s3_17 10080@rmf .
v1/3 =6 108kI 762oI 1008AP 129AT 54Ad 33Ag 330As6_10 1386ET 2160EX 72Ed 864EY 1098Hg 504IL 1008IR 252IT
   516Ih21 1512MJ 1008Ph1 264SJ 492Td 1008Us6_10 2016cd 462fJ 44gh1 88gs6_10 240Jh1 276Js6_10 3024@rmf .
h5/8 =21/8 27lA 54pA 228pF 36pg 78pJ 50ps4_10 40AM 168AP 63Af 112As4_17 264ET 264EW 408EY 24HM 336HP 252Hg
   128Hs4_17 336IR 128Is4_10 152MJ 160Ld 448cd 36gs4_17 672@rmf .
d7/24 =63 912oE 1056AM 5376AP 1512Af 3579As4_45 3519As9_45 6336ET 6336EW 2800Ed 9792EY 3408FI 5760Hg 528IL
   2256IK 5376IR 2592IV 2592IW 1792IJ 3408MJ 864Mh1 3360Ld 5376Ph1 360bd 10632cd 576gh1 576gs19_45 1792Js9_45
   16128@rmf .
=4 72op 288pJ 301AI 672AP 262Ah1 546As4_53 1440ET 1440EX 108Eg 576EY 756Hg 72IL 336IK 672IR 264IV 264IW
   168Is4_53 1008MJ 672Ph1 1008bd 1008cd 756fJ 168Jh1 2016@rmf .
#12 h1/2 h3/8 h1/3 =153900 5180850AK 9695700AP 61155AU 538245AZ 2342770As25_1 5400900EL 19024470EU 19391400EX
   1606540Es25_1 5400900HM 9695700IL 7499700IK 4847850IP 16200IZ 1323920Is25_1 4075200MJ 1098000Mh6 7336980OJ
   969570PJ 2999880Ps25_1 878400Rs25_1 244620SJ 244620TZ 5171040Zg 8310600cd 775008JJ 565112s25_1s25_1
   19391400@rmf .
=507/4 53088ll 300120lT 133452nS 6516nJ 360540nh4 63648pT 172017AK 356265AP 11121AU 493890EK 627062EU
   786240EX 157976Es2_40 393120IL 239808IK 245700IP 51104Is2_40 393120MJ 38096Os2_40 49140PJ 196560Ps2_40
   242512Ss2_40 242512UZ 209664Zg 336960cd 51104s2_21s2_40 786240@rmf .
w3/4 h7/16 =13/8 7600kk 1552kZ 11064ln 2520nt 2016nR 1470nb 40pc 5528tK 84AL 4116AP 2714As38_21 8774ET 1306EU
   10080EX 25Ec 5040IL 2296IK 4032IP 504Md 5544MJ 4550Kd 254KJ 4032Ps38_21 2688Zg 560as38_21 4240cd 10080@rmf
   .
v3/16 =3078 25312kI 102144op 34448oI 191568pP 72640tK 292272tR 4712td 84280tJ 73068AL 253893AP 92016As26_15
   50352EP 483840ET 483840EX 22560Es26_15 95784IL 59464IK 388056MJ 189264Kd 217664Os26_15 129024Zg 207360cd
   483840@rmf .
=0 758100lZ 65100mo 2772000mT 2772000mX 154485mc 21303000me 1420200mg 414600nb 737520oc 693000pL 352856pg
   313950ps3_15 693000tM 617400tK 1550475tb 205800tJ 108150ts3_15 1386000CP 1680675Mb 1386000Ms3_15 1680675Lb
   1207136Os3_15 1848000Pb 1848000Pc 14784000Pe 14784000Pi 16744Zg 25210125be 1680675bg 162120cJ
   5292840is3_15 1386000@rmf .
v1/6 =55917 66816pT 231936pX 456996qQ 5615968qU 345920qd 3148544qY 10160AL 876816AK 3959769AP 55800As2_3
   2939328ET 6664960EX 562644GP 4377580IL 749780IK 2250160IP 1942720IT 682496IX 864448Is7_3 4464900MJ
   12080Ms2_3 40640Ld 2144720Ps2_3 105440Rs7_3 1898176Ss7_3 2630528Us2_3 527872Vs7_3 2343936Zg 3767040cd
   864448Js2_3 1210368Ys2_3 8789760@rmf .
=0 930kc 5040lL 1260lX 2520lZ 2520ls3_3 7560mT 3360mc 78480me 990mg 5040nP 6300nb 1515oc 5040pP 1260pT 3465pg
   51975qi 1260qY 4410EX 5040Ms3_3 1260Kb 4800Kc 4704Os3_3 2800PS 2800PU 2800Pe 2800Pf 32340be 2940bf 29400bi
   600cc 336gs3_3 15120is3_3 5040@rmf .
h7/12 =0 2646kl 1764kM 366kg 8622ki 3528lP 390lb 3528ls3_17 882mn 3432mT 978mU 1764mW 2646mX 2646mY 1512oc
   2256tb 1176Ib 3528Ms3_17 41160Pa 5880Pc 5880Pe 5880Pf 1600bb 25600be 1600bg 1600bi 378cJ 360cs3_17
   24672es3_17 1614gs7_17 5511is3_17 9063is6_17 3528@rmf .
=3173/16 17550kc 43125nI 122850nb 48058oZ 29006AP 78000ET 78000EX 29494EY 2643Es9_10 44364HP 51188IR 3412IT
   3412IW 8775Ic 64710Is9_10 54600MJ 17680OZ 6824Ph1 3412SZ 3412VZ 29120Zg 20909ZJ 41990Zs9_10 38025cd 1811JJ
   6824Ys9_10 104992@rmf 4208@rmy1 .
#13 =1911827865/8 2594039040nt 1729359360nI 496402560nR 5833209600nS 877590720nb 1729359360nh1 248651712oc
   248201280pP 3438035280AP 1559224080AZ 162773767Ac 3742028640ET 2988371520EU 10376156160EX 277904736Hc
   5188078080IL 1297019520IK 3417351840IP 729151200IT 1297019520IZ 1864887840Ib 5515584Mc 5312178720MJ
   88249344LO 798835584KO 1458302400KU 88249344OP 214806258Oc 3293251200Ph1 5515584Qc 124100640RZ 82733760Rb
   486100800ST 486100800UU 729151200UZ 1297019520Zh1 98600850ac 1479012750bb 538164864cJ 10376156160@rmf .
#21 h1/2 w5/6 h5/12 w3/4 h3/8 w17/24 =1815395425/16 1887423600mT 9258911680mU 2407172560qU 208291080qW
   1067801575AM 2020399205AK 4951303400AP 34715180AX 2827331940Ad 2357505690EL 123104040EK 3632721600EW
   4354248120EX 1365876800GP 1257042960Hg 4201775940IL 1534021120IK 562015600Ih4 1122870540Ld
   2731753600Ps64_40 2731753600Rd 4907755008Sh4 4600054400Ss64_40 3837102824Ts64_15 2023738824Us64_15
   138860720Wd 1955400160cd 138860720Ys64_15 368371200s64_15s64_15 193644400s64_40s64_40 2933100240@rmf
   5262160560@cmf .
=0 18996lp 120lV 17192le 2642lf 14550li 33570lY 1752nW 75384op 69732oT 70380oX 288od 891116oe 126263og 7275oi
   12960pM 15192pL 432pP 1248tM 432tP 2425tc 522AP 120BL 768Ld 288KU 96Kd 480Ss64_32 192Td 288Uc 864Ue 864Ui
   864Wb 96Wd 6912We 864Wg 864Wi 36834dY 36930Ys64_32 864@cmf .
=0 922040mU 15480oI 127872oS 116100pT 263440qU 231120qW 38700tt 248490AM 590700AP 105930AX 399945Ad 631440EK
   955440EW 850608IL 567072IK 472560IP 104832Ms25_32 472560Ph9 927576Sh9 812556Td 567504Ts25_32 1099076Ud
   864344Us25_32 462240Wd 462240Ys25_32 472560@cmf 945120@cmy15 .
=0 480oS 240pU 60qQ 240qT 480qU 320qY 80AM 231AP 40AX 220Ad 240As25_3 20EL 220EK 320EW 36GP 280IL 200IK 96IP
   40Ms25_3 96Ps25_3 240Td 240Ud 160Wd 160Ys25_3 480@cmy15 .
=1/12 2kA 1qA 2Ad 2As2_3 .
=0 60240lR 52110tH 125832tR 92604th52 139266AP 2967AT 33135As2_10 272598ET 278532EW 40494Es2_10 25578HH
   218292HM 138096Hg 92460IP 92460IT 92460IW 288Ih52 25290Is2_10 60240Ld 33372Ps2_10 59088Qd 125660Td
   93148Us2_10 214816cd 184920dY 92460Yh52 184920Ys2_10 322224@rmf 48768@cmf .
v1/6 =0 271856kY 44512oM 125748AP 10164AT 13388AW 21098Ad 16351As2_10 130768ET 168832EW 51084Ed 38994HH
   154448HM 124992Hg 5688Hh102 83832IP 184232IT 139720IW 44682Is2_10 46848Ld 78144Ph102 5688Rh102 48304Sh102
   59904Us2_10 3792Vh102 194432cd 45968dY 189480Ys2_10 291648@rmf 43680@cmf .
h7/12 =1/12 2lA 1pA 2Ad 2As3_10 .
v1/4 =333/2 6750pF 25044pT 35208pU 131868pW 100836pY 41472qt 22248qX 81252tM 47592tV 26640AP 2997AR 20136AT
   21834Ad 10734As3_53 12252ET 13896EX 21312HP 13320Hd 39960Hg 13320Hs3_53 21312IR 888IT 25308Qd 25308Qs3_53
   888Sd 95904Wd 62160cd 81432dY 81432Ys3_53 9472@rqf 45288@rmy15 38480@rqy15 .
h5/8 =1510497 278333184lU 356310288oI 694680pT 637957728qt 159035760tR 29153952tV 66832704td 251228520AP
   152201423AT 18865812As11_53 205284792ET 6977760EX 26237616Fs11_53 72975204HP 111410316HR 362519280Hg
   43976412IP 299444868IR 63344112IT 372731712IX 590409864Mh21 159035760Qd 167699088Us11_53 108014112Vh21
   1289859552Wd 1004914080Ws11_53 563918880cd 748088064dY 643733088Ys11_53 410855184@rmf 435023136@rqf .
v7/24 =1530 318240ns11_122 368424op 5016oI 1242960oM 36480oV 742680pX 140304qh265 245979AP 48546AR 145464AT
   44832Bh265 129480ET 90864Fs11_122 367200Hg 186408IP 27792IR 290928IT 144120IX 230080Kh265 214200Ph265
   111168Us11_122 7520Vh265 1491072Wd 441744Ws11_122 139928Xs11_122 571200cd 290928dY 470688Ys11_122
   416160@rmf 440640@rqf .
=20450928 6324893982oM 1869012288qY 848327424ts6_122 251012256ts19_122 3435755904AP 1080428847AT 210578577AX
   3357441558ET 3621182058EX 245916108Ed 4417400448Hg 397360992Hh1 3269208996IP 166546908IR 4622421552IT
   6098381592IW 10795884IY 397360992Is19_122 4448407512Mh1 564508356Ms19_122 2164423176Ld 3435755904Ph1
   2678058768Us6_122 1458661584Vh1 1364458120Wd 3673564432Ws6_122 6871511808cd 298397620dY 2253556288Ys6_122
   8655480672@rmf 1651787040@rqf .
#22 h1/2 w5/6 h5/12 w3/4 h3/8 w17/24 =164896345575/4 2219686750080mT 5649823447920mU 2253560182080oS
   769377255840pT 1020339096480pU 175363873200qh4 28812882240tI 450102656880td 324378631920AM 1773343232325AP
   1038811465680EL 1501511912640EW 2281620316320EX 945783057240GP 1242808850640HM 1891566114480IL
   2017047034800IK 630522038160IP 329198587680Is64_40 648757263840Ld 630522038160Ps64_40 1617310613760Ss64_40
   20038542160Zh4 711605163600cd 265665927744gh4 177110618496gs64_15 93280238480h4s64_15
   215879807040s64_40s64_40 1660412048400@rmf 2122720180560@cmf .
d17/48 =410784817105/24 2476694210616mU 204850272720mh155 2175004357904nS 772666760884pT 414148662856pU
   235128093468qT 876755256000qW 160586188800qh155 416799588520AM 729075761925AP 707207725920EL
   770098229760EX 548951161920GP 3543053280Gs64_32 62890503840HM 18738881280Hg 1261804370880IL 349389013680IK
   274475580960IP 292251752000IX 58109508480Is64_32 322158611040Ld 274475580960Ps64_62 539080281808Ss64_32
   232338425312Ss64_62 240181949840Xs64_32 301160592000cd 81201818880gh155 62462937600gs64_62
   24985175040gs64_142 52069802160Ys64_32 58109508480s64_62s64_62 702708048000@rmf 944145437760@cmf .
w35/48 =157616824075/32 604836386472mT 813730849832mU 126708160mh155 60731883696nS 434400437992oS
   82476247044pT 215409087364pU 103330468680tt 126205256960tI 2929388160ts145_62 35553423360AM 240841987635AP
   338179149840EW 195965456400EX 190765930800GP 195965456400HM 267072303120IL 333538723280IK 76306372320IP
   71106846720Ld 76306372320Ps145_62 292914308960Ss145_62 19819346080Ud 32981782400Zg 53006436000cd
   27276294720dh155 27276294720s145_62s145_62 123681684000@rmf 410462922240@cmf .
d35/96 =32227672656235/768 7355265273108mU 807620605680mh86 9050290538072nS 3039335185642pT 1547095617088pU
   1423046739114qT 2926435920240qW 474249665400qh86 1041048778945AM 1993036625520AP 182902245015AX
   1346888487000EL 1212148118440EX 1982710010880GP 161875891800HM 3585256579800IL 1006470364200IK
   660903336960IP 975478640080IX 1261437006480Ld 660903336960Ps145_142 630003456656Ss145_142
   1903377150304Ss145_161 204071590160Ud 382246119360Ws145_161 593232520720Xs145_161 275577960000Zg
   442893150000cd 176426448240dh86 176426448240s145_142s145_142 1033417350000@rmf 3592906008720@cmf .
w71/96 =16163885544155/384 6074143328528mT 8548764270608mU 231671342880mh86 7061129440544nS 1722046223888oS
   1882109153336pT 3218155868216pU 1340337817440qh86 704985080880tt 702501660480AM 15010393800AK
   2590017236025AP 4411033688160EW 1601027046240EX 2576597457600GP 1601027046240HM 3006030367200IL
   3674053724640IK 858865819200IP 1405003320960Ld 858865819200Ps145_142 3411155622720Ss145_142 689572594880Ud
   167961319680Zg 269937835200cd 279773433120dh86 279773433120s145_142s145_142 629854948800@rmf
   5382205785600@cmf .
d71/192 =23636734016147035/48 3839675789645760mh86 156738633353153488nS 53579311699318028pT
   87184945345346828pU 22429373080764960pZ 26102396161446396qT 65456600209200636qU 40467882925064640qW
   10587856783610400qh86 16556357139242330AM 30446240118972975AP 3625247845370374AX 24071383843360320EL
   17274045603011904EX 36964540849051200GP 54851028579164160IL 16203767918075520IK 10561297385443200IP
   16187153170025856IX 28467868048615680Ld 10561297385443200Ps145_296 27931809889539424Ss145_296
   14615091679417376Ss145_319 8517656655171200Ud 9389814929677440Ws145_319 6797338240348416Xs145_319
   1841826407715840Zg 2960078155257600cd 192731163628800dh86 192731163628800s145_319s145_319
   6906849028934400@rmf 67022232669168000@cmf .
=0 158077920kW 258852594lp 98724769lS 5692687ld 51798747mT 164711547mU 4587082500oo 4705640940op 3477714240oW
   16442034pM 202155954pL 100774674pU 3635792160pW 39519480ps145_319 26346320AP 79038960BL 79038960CP
   7738080HM 67867800IK 16028880MZ 55272000Ms145_319 16863847Kd 42994237SZ 4099810Ss145_319 13126113Td
   79038960@cmf .
v1/24 d17/48 =146269855/4 144228000lh254 1391289120mT 5704250016nS 1600029576pT 3481267656pU 1192659720ph254
   3142605600qU 160629840qW 162100272tS 823677015AM 95794400AK 1884859200AP 46235155As64_32 1722060480EL
   3860403120EX 255652320GM 3133231080IL 743573880IK 1005258240IP 53543280IX 941345160Mh254 972911520Os64_32
   1005258240Ph254 1776591360Ss64_32 53543280Ws64_32 450468480Zg 723967200cd 1689256800@rmf 2331776160@cmf .
v1/48 d35/96 =1035912573751865/96 1228850788513200mT 57133737549600nI 2623735732907360nS
   188160508800os145_161 187864003819680pH 185848332462040pT 1361133054675640pU 261998566755120ph186
   861203498557680qU 591583405098960qW 172070161957920qs128_161 91292342562240th186 277291974565875AM
   628531874769120AP 36973962818685AX 566883110256120EX 1165856209289112IL 248248152077088IK
   251412749907648IP 197194468366320IX 226753244102448Mh186 61648764513000Ld 251412749907648Ph186
   685777888580000Ss145_161 59347799539040Td 197194468366320Ws145_161 74423009035200Zg 119608407378000cd
   279086283882000@rmf 977977465656240@cmf .
v1/96 d71/192 =118283817461465/192 7712996638080ks269_319 11206645059840lh186 108910788008640mT
   150879730094400mU 176860075706864nS 30921292260480pH 15200662345444pT 38145197564644pU 16156459859520ph186
   33797016879360qW 7482958015680qs269_319 53345859910088tS 23455481766535AM 186166011180AK 50695525319040AP
   1892280892985AX 50695525319040EX 98011348950144IL 14851969297536IK 20278210127616IP 16898508439680IX
   20278210127616Mh186 20278210127616Ph186 58295141809920Ss269_319 11969933871360Td 16898508439680Ws269_319
   2444837015040Zg 3929202345600cd 9168138806400@rmf 92222911831680@cmf .
v1/192 =0 5378227327677kp 174450666664kW 15975270296kY 41416381858mT 195747641492mU 6857600706mh186
   5637712884543np 5525752635000oo 4379796550080oW 246451161216pL 28272824126pT 116775211708pU
   4570222487040pW 40748883534ps145_319 31737656160AP 129500972010BL 95212968480CP 19787986436HM
   73001432520IK 2251710498MS 2251710498MV 2251710498MY 75424982044Ms145_319 29069136666Kd 40282894138Sh186
   16448166248Ss145_319 15812153694Td 95212968480@cmf .
=380552007322975/24 578973825301248lh186 3926262009605752mT 5699472864408952mU 4553728598508160nS
   441357875205120oI 702965533242644pT 1264989742241684pU 681102347519280pZ 275070600257616ph186
   964956375502080qW 429992964900384tI 1967955275484328tS 760899158418095AM 1639904956546080AP
   59053319854945AX 192470393292960EL 1832375349839040EX 3106326118224768IL 454495899366912IK
   655961982618432IP 482478187751040IX 655961982618432Mh186 655961982618432Ph186 1925471413208320Ss269_319
   491724310992640Td 482478187751040Ws269_319 28597473354240Zg 45960225033600cd 107240525078400@rmf
   3172569388013760@cmf .
=187463192701595/192 172110230601556mT 236670589814356mU 11536926034944nI 111896416456640nS 19751481655968oI
   36244448133942pT 74393751305142pU 45300963496320ph186 56919170738400qW 14233872735840qs128_319
   155311392965324tS 10096357880352th186 34375758391405AM 78949534873440AP 5099009045315AX 78212230713120EX
   148644541596672IL 28329179735808IK 31579813949376IP 22767668295360IX 31284892285248Mh186 737304160320Ld
   31579813949376Ph186 89346387052480Ss128_319 16319215835200Td 22767668295360Ws145_319 5123457588480Zg
   8234128267200cd 19212965956800@rmf 138686103790080@cmf .
=76753005/4 153499080lh254 1704875532mT 4631654172mU 613996320mW 280717248nI 801324336nS 779799258pT
   500943282pU 480222588ph254 184474284tI 1970384708tS 494656015AM 1197029925AP 63957950AX 969833760EL
   2246665680EX 1915247880IL 498987972IK 638415960IP 638415960Mh254 635594724Kd 638415960Ph254
   1379284336Ss56_161 61346704Td 176756160Zg 284072400cd 662835600@rmf 1890828240@cmf .
=97257765/8 719246880mT 2991615120mU 637847820pT 342792624tI 22706220tR 985023180tS 69992400AK 733367420AP
   59765319As25_32 875499660EL 1750999320EX 22706220GM 4339692Gs25_32 858469995HM 53571840Hg 881176215IL
   529539375IK 577611448IP 110146128Is22_32 11353110Mh9 686751210Kd 568528960Ph9 9082488Ps25_32
   688965120Ss22_32 5385600Us25_32 365914800cd 40178880gh9 80357760gs22_32 53571840gs56_32 110146128h9s25_32
   853801200@rmf 897198120@cmf .
d3/8 v1/24 h19/48 v1/48 h37/96 v1/96 h73/192 v1/192 =0 9854553336000kp 9811751009280np 9704487864000oo
   4039040248320oW 84655825920pL 193660032864pT 69792115104pU 4124977274880pW 42968513280ps145_160
   20004757760qS 1763663040qV 1281200640qW 86419488960qY 37218999695AK 28645675520AP 82409700480BL
   85937026560CP 726013560ET 85695795360MZ 241231200Ms145_160 85937026560Kd 9723954000Os145_160
   49259354192Ss145_160 13476859184Td 2739616384Ud 85937026560@cmf .
=45468214464218 2042576700645120mU 4572000674191872mW 438604767457920oE 7477314852072192oS 7075528991375232pT
   10173526316052480pU 3575059029093888pW 4125240560689920ph469 2290732023647062qA 2007128914548480qH
   776784271183872qQ 2035347218018688qT 3575059029093888qY 1617557536147968ts269_160 548314395904239AM
   4867038949136448AP 1404212139816312AX 587175775460352EL 3460351888016640EX 6097293683381376IL
   4003260327626112IK 1553568542367744IP 3224117570825088Mh469 1553568542367744Ps269_160
   5461703974967808Ss269_160 1418009456027136Td 77809966940160Zg 125051732582400cd 291787376025600@rmf
   9029623878180864@cmf .
=416643572442965/192 256001952088955kA 43757818274880oE 42053532956160oS 353709843084480pT 496595307967680pU
   3815203481280pW 138248044644480ph289 2466773705280ph469 227015125630080qU 3815203481280qW 19378100776320qZ
   4638660851520ts269_160 80268129426690AM 162364377188160AP 914059167390AX 158549173706880EL
   320913550895040EX 259783003501056IL 22880920501824IK 64945750875264IP 64945750875264Mh186 71543710223040Kd
   64945750875264Ph186 190098159536640Ss269_160 46784519738880Td 3685396753920Zg 5922959068800cd
   13820237827200@rmf 310908516549120@cmf .
=288815975546925/16 931661159316480mU 2008807476084480mW 1452865528675200oS 2019428437606080pT
   2842852077585600pU 819371958140160pW 655800481871040ph289 794535275271725qA 749905907466240qH
   664450722389760qT 819371958140160qY 134222532778560ts145_160 304018077218360AM 1443933348520320AP
   417948597041800AX 29843631408000EL 1064091000858240EX 2146418966004480IL 1075698933150720IK
   577573339408128IP 741447731036160Mh186 577573339408128Ph186 1610441121112320Ss128_160 327058088881920Td
   91973062379520Zg 147813850252800cd 179423109452160ds128_160 179423109452160s145_160s145_160
   344898983923200@rmf 2542967713117440@cmf .
=17422671139275/32 43597216332360kA 69554109948640mU 16713525734880mW 57333820804440pT 48085661968360pU
   17017272725280ph120 960364122720ps128_160 2646499022720qT 8984552141280qh120 12658111979608AM
   28966490847903AP 1915091490455AX 20429811888240EL 49216386643920EX 46058519609088IL 8213799995592IK
   11514629902272IP 11514629902272Ms128_160 10739587329240Kd 11514629902272Ps128_160 19894513337440Ss128_160
   12311269639360Ss269_160 5670208820960Td 2096242740480Zg 3368961547200cd 2106069372000ds145_160
   2106069372000s145_160s145_160 7860910276800@rmf 49712239234560@cmf .
=464431718455/12 4344211695360mU 517054840800op 968596431840oS 3141401609520pT 3312870648240pU 684075229920pW
   1185414572160ps56_160 1509496867710qA 1005733865280qH 14236223680qT 684075229920qY 1001067208350AM
   2541972902931AP 142515672900AX 1865455317920EL 4368293272800EX 3777603228800IL 1025580290160IK
   1010473700544IP 1274765273920Ms56_160 1191774048720Kd 505236850272Ps56_160 505236850272Ps64_160
   2689822894400Ss56_160 160439715520Td 349706353920Zg 562028068800cd 213775733120ds56_160
   213775733120s56_160s64_160 1311398827200@rmf 3740969675520@cmf .
=5181995303/3 62167261768kA 34090204576mT 234260796448mU 27214271808mW 108406138048pT 84058537216pU
   16295904928ph69 22242413504ps56_213 26050841184qh69 34382628575AM 78284977995AP 2834819980AX 68527922976EL
   150662981856EX 123202588320IL 28893729024IK 41067529440IP 41067529440Ms56_213 44446494240Kd
   41067529440Ps56_213 52358089792Ss56_213 35099398272Ss128_213 3410188096Td 12001678080Zg 19288411200cd
   4957247136ds64_213 4957247136s64_213s64_213 45006292800@rmf 119263824960@cmf .
=312688315/144 179281760mU 25528160mW 23837600op 331983420pT 7761020pU 163586360pW 68364270ps22_213
   13889161qA 30093672qQ 163586360qY 23592600qh69 20957275AM 65398300AK 150468360AP 29391740AX 22730880EL
   124586280EX 168215840IL 60187344IP 10800980Is22_213 132720880Ms22_213 104241040Kd 88946800Os25_213
   60187344Ps25_213 117438720Ss22_213 39146240Zg 62913600cd 8115280ds25_213 18916260s22_213s25_213
   146798400@rmf 154138320@cmf .
w19/24 h19/48 =0 14625744lP 22280352lW 17359728mo 3014008mT 1051192mU 26459136mY 900600mh254 73651068oo
   94629144op 3362240oS 16476og 37711584pL 11632800pT 2128368pU 2792352pW 6412272ps145_213 8836387AP
   18842556Mi 6746592Ms145_213 7879152Ld 494280Lf 18842556Li 18228144KK 24545472KW 527232KX 18842556Kb
   7647192Kd 582811536Ke 37564980Kg 8561704Sh254 2581720Td 376090560We 25039752Wg 32952Xg 14625744@cmf .
=3237004795/16 31194710800mT 37509364240mU 15651654240pT 9335816304ph69 2900722788tt 997447200tR 2857731816td
   16860384ts64_213 4964419580AK 12115510425AP 12924159000EW 11926711800EX 3144364600GP 12300754500HM
   12134513300IL 3893083180IK 4141811800IP 415603000Mh9 11226743040Kd 4141811800Ps64_213 6553690560Sh69
   7401781600Ss64_213 3350614240Td 569768640Zg 915699600cd 819568536ds64_213 819568536s64_213s64_213
   2136632400@rmf 22714238400@cmf .
=459837759225/16 14396683188112mT 3215740738320mW 113716607472pT 3062224143960ph69 3454380844560qU
   1640546504520qW 430148471415AL 562107465210AK 2592760644320AP 558210116530AX 2642879227560EX
   1414233078720GP 2317432035840HM 3278778008800IL 942822052480IP 468727572720IX 594485651600Mh9
   3276719585080Kh9 409058671120Ps64_3 533763381360Rs64_3 1891977914360Sh9 475316819696Sh69 4873676848392Td
   2702822648448Us64_54 84217807520Zg 135350047800cd 1474532796120dh9 246255100560dh69 468727572720Ys64_54
   1720787896680h9s64_3 315816778200@rmf 5341115536680@cmf .
=5623/4 27478512km 3330948kq 2313120kS 18817692mT 1935348mU 844632mW 2430432pT 8184435tM 9495504tK 1541717AL
   3904026AP 70386AX 417854As2_3 8501172EX 1037652Es2_3 1115436GP 2724786IL 2230872IP 5987544Mh52 368314Ms2_3
   8274006Kd 2073716Ps2_3 157156Rs2_3 3162368Ss2_3 1272768Zg 2045520cd 4772880@rmf 3537584@cmf 613024@cmy15 .
d5/12 =34463470/3 1427029920ln 1110912000lL 2061318720mW 40126320np 1089216000nS 8674603200nf 5229674400pL
   5047834320pT 807660240qq 4810232640qT 237601680qU 2516099520qW 1440870795AP 381451520AX 27754080Ag
   40876320Eg 80497612Es2_10 886689720GP 138864000IL 886689720IP 1258049760IX 46582160Is2_10 555456000Ms2_17
   2852438880Ld 886689720Ps2_17 1918328936Ss2_10 623286904Vd 798033600cd 496554240gs2_10 634762856Ys2_10
   46582160s2_10s2_17 1703204000@rmf 1684680480@cmf 158874400@rmy3 .
w11/12 =1443 6387656mT 1643040ph52 2127068qT 2291040ts25_17 63480AL 1292928AP 345765Ad 2062224EW 523632EX
   970464Es25_10 2141328GK 1419888HM 1147824HK 620736IL 323232IP 710992IT 396672Ms25_17 471792Ld 323726Nh52
   969696Rd 1292928Rs25_17 287570Sh52 404928Ss25_17 2041358Td 1474672Us25_10 2585856@cmf .
=0 504lH 1008lP 138464le 2984li 4071np 39nX 9032ng 1260op 2016oM 64ob 145856oe 588og 1556oi 387pH 1008tM
   1492tb 504AP 504Bd 1395HX 1635Os25_53 381Ss25_53 2016Tb 2016Tc 16128Te 16128Ti 14112Wa 2016Wc 1008Wd
   2016We 2016Wf 5232dY 4845Ys25_53 1008@cmf .
v1/6 d5/12 =249295144 29183429440kU 78240414336nM 6330443280nh102 7770971712pL 5618217024ps7_10 3659201184qT
   3885485856qU 1040833920qW 46891178880qX 17973611208AP 242638217Ag 6079762328As2_10 6830425728EP
   31604293120ET 12539903040EW 970552868Hg 9705598896IP 18364058240IT 23966006400IW 1089451776Mh102
   22195096896Ld 16536024624Ph102 6830425728Rd 7896069928Zg 22049015040cd 13155829596dh102 3992259516ds2_10
   14558293020fh102 3882211472gs22_10 17575071360Ys2_10 17148089112h102s7_10 43545927040@rmf 3195467520@rqf
   1035545280@cmf 4706307200@rmy3 .
=0 23064600kU 13998500kX 2444960kY 11675580mW 19374650oX 5442757oh102 14859495AP 18590180ET 13974870EW
   1790750Ed 12028940HM 5122966Hh102 9906330IP 21035140IT 23704520IW 825856Is2_53 3891860Mh102 339602Kh102
   9906330Ph102 2784562Sh102 3359010Td 522660Vd 1198668Xs2_53 8748320Zg 14059800cd 4297110ds2_53
   21983192Ys2_53 32806200@rmf 6819120@cmf .
h7/12 =5308096 121752288lR 119932896lS 389102688lV 1066502400mU 629699616mW 738943452ot 265021611od
   352035936pW 475562052AP 68886384AT 73316832AX 661419792ET 369143136EW 399259872EX 283221288IP 239865792IT
   18533376IW 101998752Is3_10 319235328Mh102 921502080Ms3_10 691424896Os3_10 283221288Ph102 239865792Us3_10
   334569984Zg 238623616bd 503612672cd 108058098ds3_10 97810830h102h102 112246020h102s3_10 1245370752@rmf
   9266688@rqf .
v1/4 d3/8 w23/24 =2893185/8 3972984mU 8708400mY 3922605pA 2016000pF 486000pM 1386240pP 11096628pU 4820400pY
   11624400qW 9425040tM 1386240tR 6507624tS 2916000ts117_53 11289620AP 2655978AT 233100AX 9292680ET
   19459800EX 9592640IP 16222104IT 5832000IW 6952800Is117_45 26690400Ms117_45 9592640Ph127 1298352Ss117_45
   15576456Us117_53 8413440Zg 13521600cd 1944000Ys117_53 6952800h127s117_45 29606400@rmf 1944000@rqf .
=323138 972935712nb 658519215pq 167348612pB 191875520pU 391330688pW 327417391pd 1419281152pY
   1659047727ps117_122 517789152qt 4867723008qW 416972448qc 420927360tV 2918807136tb 427279424ts117_122
   762492192AP 74469472AT 2454212992ET 1524984384HP 1027232064IP 497752320IR 88055328IT 16860800IW
   1722158464IX 1239052032Mh21 1752694272Ms117_122 507700448Td 595755776Us117_122 86543360VZ 748462624Zg
   972935712Zi 1168138656cd 2137187456@rmf 912781312@rqf .
=1713858 246539808kZ 3500185968mW 2265114432mX 1061091840mY 588904968pP 63449284pg 745927488ps3_122
   904064580qt 344972880qW 284325888tM 616089492tR 1427608890tf 194840904ts3_122 609221808AP 48645AR
   132636480AT 1290446400ET 307998930IR 6662400MZ 1218203736Mh21 588813336PZ 280814406Rd 55506480Vh21
   115786560Vs3_122 377141520Wd 930880128Xd 422148668Zg 780425280cd 63449284gs3_122 1081334976@rmf
   739657344@rqf .
h5/8 w23/24 =716842638 33158519040kY 7445967360mW 82419002880nM 38560830720oM 5287746912oQ 1537041536oU
   5791935360oY 4774748928tS 3187100160tV 11461731840th21 3263673600ts11_53 23014156011AP 4454367744AT
   2055029088As11_45 22185854080ET 38457296640EX 25164281688GP 13016701440Gs11_45 3989307392Hg 13251023184IP
   32650984448IT 23047234560IW 2885702400IX 42151426560Ms11_45 13251023184Ps11_45 3714231808Ss11_45
   16908577536Us11_53 27248394240cd 2991980544gh21 5983961088gs11_45 3989307392gs11_107 19456638720Ys11_53
   60341437440@rmf 3238149120@rqf .
d17/48 =1194341811/32 1760604096lR 1520696832lh389 71635968nE 229358976nI 10174930752nM 814760064ns11_122
   152906884oI 3113664768qX 281377152qY 1150651032AP 267647160AT 73507647As11_107 1766007744ET 1134349056EX
   39753792Fs11_107 980848992HP 980848992IP 980848992IT 613825144IW 1490955272IX 367023848Mh389
   3064693920Ms11_107 696770016Td 865801920Us11_122 992613888Zg 1595272320cd 2701824Yh389 809115264Ys11_122
   3075820416@rmf 646481664@rqf .
=56457063 182621267424lq 12067537344lV 149595476256ls79_122 643407807840mW 394303265472ot 111994280100oI
   31201105452od 64649940096pP 439910604528qW 83076860160qX 122855657580qc 58734982032tV 573326402040tb
   35036613458tg 129933378008AP 12395065872AT 425960480064ET 262560503520HP 176703460704IP 53532072768IR
   24790131744IT 28131383904IW 268763608128IX 10237971465Ic 371215425792Mh389 118547693280Ms79_122
   32324970048Rd 74370395232Td 99160526976Us79_122 17627162976VZ 108180801764Zg 173862002835cd
   12740586712gh389 286663201020is79_122 367859929536@rmf 157261077504@rqf .
v7/24 d17/48 =122661584089785/16 1884284446906368nM 76194551216160nV 122591685312720pR 458344112866848pW
   1483365378265992qX 75689544227544qY 122591685312720tR 437144152817385AP 97925522460870AT 566355107615856ET
   183588326087088EX 2610901437111Hg 254769727797000IP 419028205774152IT 368311569918864IW 331829003411568IX
   97908759179088Is28_122 559537375532304Mh265 471593204774016Ms28_122 254769727797000Ph265 203189424195888Td
   462796530286584Us11_122 311027594112474Zg 541826692205760cd 40051769528784ds11_122 169708593412215fh265
   1740600958074gs11_122 10443605748444gs28_122 19271862332736Ys11_122 140149237350720Ys28_122
   6086804153872h265h265 13650186404608h265s28_122 118223538149392h265s74_122 993902544989952@rmf
   270359736823488@rqf .
=28650216 9059433992kA 7505871968kI 8236038272kY 1062133280kh265 103879278720mW 45794522592oM 58315562872ob
   528928589og 10093248384ps11_255 84921260928qX 6814620384qh265 34040098848tR 26650833552AP 5147523920AT
   6354565056EP 52169690048ET 17071673472IR 16472076544IT 19802045760IW 30296170688IX 4165397348Ic
   6169665952Is11_255 21233432640MZ 36293117952Mh265 10977110976Ph265 6094562496Ps11_255 16472076544Us11_255
   3519566848Vh265 20541029222Zg 30547098652cd 9067347240fh265 453367362gs11_255 6169665952h265s11_255
   54186932352@rmf 26808891648@rqf .
=152826625/2 12314454000mW 747781800mY 23113211700oM 10553998224qX 7282822800qY 2477724300tV
   5030746660ts6_122 12837436500AP 4132811875AT 11894732550ET 13457007916EX 11981274000IP 856162500IR
   17495790700IT 18350765800IW 864055432IX 1858905200Is19_122 23725122580Mh1 2748570200Ms19_122
   12837436500Ph1 586029020Sh1 11262536720Us6_122 1725110920Vh1 4107374480Ws6_122 2230473728Xd 10269949200Zg
   16505275500cd 6819283000Ys6_122 1858905200h1h1 32390435300@rmf 6121874200@rqf .
#23 h1/2 w5/6 =15759/2 376143op 157590oR 258840ob 243168oj 78168pW 78168tV 229923th4 183646AL 393975AP
   229871AX 2781Ac 8243As2_3 9984Dc 189246Ds2_3 22798GZ 570Gc 62390Gs2_3 550938HM 150024HK 276096IL 315180IP
   426320Ns2_3 315180Rs2_3 480236TZ 1891080Tj 87238UZ 433686WZ 867372Wj 433686ZY 166860bs2_3 166860@rmf
   778680@cmf .
d5/12 =97344235/12 443925492np 1182025920nR 3306603960nb 583197504pL 62308620qc 263434464tM 573197314AP
   215403936AX 112556441AZ 182768076ET 729984288EX 10393250Ec 90416640HM 635918496IL 693406488IP 79940760IZ
   967146144Lj 331227648Ks2_17 204787056Ps2_17 488619432RZ 1104966240TZ 2817663912Tj 474877560WZ 861615744Wj
   8759230Zc 386738184ZY 934629300bs2_17 42308818cj 79940760s2_17s2_17 275623688@rmf 1160214552@cmf
   155761792@rmy3 .
w11/12 =18543945/8 3067768410mT 445604355oI 3399067980oR 643774845qT 950777730qs25_10 1748148780ts25_17
   1227154845AP 81052920EP 2181944100EW 1328980800EX 2494833390GK 3454996440HM 151133850HK 613295760Hs25_17
   1860484710IL 2157974760IP 321459390IW 31959120Ms25_17 2797543300Ns25_17 2157974760Rs25_17 328446020Ss25_17
   6691691650Tj 2188433940Us25_10 642918780Wj 450043146Xh52 429881214Xs25_10 84453810Ys25_10 801716160jh52
   188420400s25_10s25_10 4153843680@cmf .
d11/24 =32251520921/48 1239638976lh31 2721837504nH 42071704272nR 62137008672nS 30600254016ns25_45
   2233909098oc 53890554000qq 5220274080qU 10171605024tK 11449350384ts25_45 34360416060AP 12165080404AT
   9757117176AX 20748822669As25_53 4818317070Dc 29209358664EW 16906483056HM 37428055488HX 25724691216IL
   25724691216IP 2610137040IT 153291135Ic 3366629328Lj 9377678160Qs25_53 35102369376Rs25_45 107126648448Tj
   75656317584Wj 28909902420bs25_45 175249437cj 38228262096Ys25_53 23981793840@rmg 62569957968@cmg .
w23/24 =1745371495/3 116679471153tt 22680213381tR 57645269178ts64_45 67469917270AP 21350594762AW 5322283456AX
   15233092161ET 58463581848EW 9797754834EX 36778014224GP 77594878550HM 117587887200HK 37213222452Hs64_45
   25305250908IL 18203065958IP 7999053405IT 25422812184Ih31 2712603292MZ 13104773192Mh31 94731879452Ns64_45
   5580225084Qh31 23783291042Rs64_45 29903261220Ss64_45 242619836235Tj 57713570040Us64_53 53345756436Wj
   7620822348Yh31 45724934088Ys64_53 11790410268js64_53 148279971336@cmg .
=0 54696kW 119196lP 1880820la 134676lb 18576nH 29412nK 92880op 64500oM 3301884oa 131064oc 84096pT 54696pW
   50310tH 27348tc 7912As64_122 59598HM 9933HP 27348Hc 2052IT 58800MT 13674Mh156 39732PS 39732PV 39732PY
   9933Qs64_122 58800TV 58800TW 882000Ta 58800Tc 43872Tj 2860704Wa 178794Wb 178794Wc 45924Wj 291024as64_122
   45924Ys64_122 74304@rmf 44892@rmg .
v1/6 d5/12 =64601901/2 2348971080kU 6673380nM 321275472nS 429322320nb 1585986360nh102 1689997512oh102
   1628678352pL 2172350208pW 2378979540ts7_10 2378979540AP 543546283AX 2385124Ac 2657919502ET 1268121750EW
   535581368Fc 2539580190HX 14310744Hc 1585986360IP 1174485540IT 314527920Ph102 1271458440Rh102 4502966068Tj
   772802150UZ 413022904Uj 7615403880Wj 2172350208Xs7_10 2903473482ZY 597860910bh102 227933290ch102
   4231521420@rmf 1387229060@cmf 725194960@cmy3 .
=0 103488kp 71752kU 30324kX 181320lP 223056mW 115290oX 24600pP 110688pT 173664pW 33990pZ 165660tK 285580ta
   10886BT 91491ET 80388HM 9840HP 16688Hc 74352Ms2_53 344840OP 344840Pa 344840Pb 9840Qs2_53 154020Tj
   2807232Wa 175452Wb 175452Wc 56100Wj 214360as2_53 32020bh102 3812ch102 56100Ys2_53 30120js2_53
   30120h102h102 125160@rmf 85680@cmf .
=22146 1429380oh1 639960pP 1491264tK 1317240tR 791856ts3_10 1234456AP 161295AT 357264AX 59094AZ 996As3_10
   434448Dc 2063712ET 24408EX 217224Hc 638496IP 735588IT 245916IW 11232Is3_10 1149984Ms3_10 299856Ph1
   338640RZ 824316Tj 980784Uj 652896Us3_10 2566164WZ 5426280Wj 1244832ZY 327888Ys3_10 11232h1s3_10
   2491704@rmf 766656@rqf 275688@cmf .
#24 =598647/4 16643184mT 8686944mW 538944nc 1794816nj 1447824oM 1431528oc 4255206qT 5237082qU 8686944qX
   6427020tK 4462920tb 7190442tj 6273904AP 1191528ET 5791296EX 7990896IL 6273904IP 4746144IT 696048IW
   3647424IX 512529IZ 2672442Ij 14478240Mj 6273904Ph1 2016240Sj 4691856UZ 4343472WZ 3184971ZZ 1134000ch1
   16672176@rmf 1811712@cmf 337824@rmg .
\end{verbatim}
\endgroup

\begingroup\small
\begin{thebibliography}{10}
\bibitem{ag}
A.~Aguilera, \emph{Frankl's conjecture at cube density $5/48$ and with
bounded numbers of generators},
\href{https://hexagonmath.org/2612.08211v1}{Hexagon 2612.08211v1} (2026).
\bibitem{survey}
H.~Bruhn and O.~Schaudt, The journey of the union-closed sets
conjecture, \emph{Graphs Combin.} \textbf{31} (2015), 2043--2074.
\bibitem{hart}
S.~Hart, A note on the edges of the $n$-cube,
\emph{Discrete Math.} \textbf{14} (1976), 157--163.
\bibitem{flow}
S.~Huang, \src{docs/frankl-flow-v1.tex}{\emph{A flow criterion and finite
witnesses for Frankl-completeness}}, repository draft v1
(28 December 2026).\par\begingroup\raggedright\footnotesize
\url{https://github.com/shenhuang343/frankl/blob/782435c10c801c827ce650c4c2587f2c34072637f697d10e9ea1824675dbd7e7/docs/frankl-flow-v1.pdf}\par\endgroup
\bibitem{long}
C.~D.~Long, \emph{Frankl's conjecture at cube density $3/50$},
\href{https://hexagonmath.org/2612.08301v2}{Hexagon 2612.08301v2} (2026).
\bibitem{poonen}
B.~Poonen, \emph{Union-closed families}, J. Combin. Theory Ser. A
\textbf{59} (1992), 253--268.
\href{https://doi.org/10.1016/0097-3165(92)90068-6}{doi:10.1016/0097-3165(92)90068-6}.
\bibitem{errata}
B.~Poonen, \emph{Remarks and errata},
\href{https://math.mit.edu/~poonen/papers/errata.pdf\#page=2}{correction to
\emph{Union-closed families}}, Theorem~1, condition 2.
\bibitem{pulaj}
J.~Pulaj, \emph{Cutting planes for families implying Frankl's conjecture},
\href{https://arxiv.org/abs/1702.05947v2}{arXiv:1702.05947v2} (2018).
\end{thebibliography}
\endgroup
\end{document}